\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{microtype,xcolor,booktabs,array}
\usepackage[unicode,colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={Four Iterated Logarithms for Undirected Shortest Paths},pdfauthor={Yilin Liu},pdfkeywords={single-source shortest paths, undirected graphs, comparison-addition model, deterministic algorithms, iterated logarithm}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}

\newcommand{\fourlog}{\log^{(4)}}
\newcommand{\dist}{\operatorname{dist}}
\allowdisplaybreaks[1]
\title{Four Iterated Logarithms for Undirected Shortest Paths}
\author{Yilin Liu}
\date{3 December 2026}
\begin{document}
\makeatletter
\begin{center}
{\Large\bfseries\parbox{\linewidth}{\centering\@title}\par}
\vspace{.8em}
{\large\@author\par}
\vspace{.4em}
{\small\@date\par}
\end{center}
\makeatother
\begin{abstract}
We give a deterministic algorithm for exact single-source shortest paths in undirected multigraphs with nonnegative real edge lengths. It runs in \(O(m+n\log^{(4)}n)\) worst-case time in the comparison--addition model and returns all source distances and a shortest-path tree. Here \(\log^{(4)}\) denotes four iterations of the logarithm. A vertex partition limits the number of distance scales that require separate initialization. A potential bounds the lengths of the walks used to propagate distances. An ordered schedule processes edge updates in constant amortized time per update. The bound is independent of the spread of the edge lengths.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(G=(V,E,w)\) be an undirected multigraph with source \(s\), \(n=|V|\), \(m=|E|\), and finite nonnegative real edge lengths \(w\). The comparison--addition model allows copying, adding and comparing real quantities. We use \(O(\log(n+m+2))\)-bit words for identifiers, counters and indices, and ordinary word operations on them. Pairs of sums represent differences. We clear fixed dyadic denominators in comparisons. Write \(\log^{(j)}\) for the \(j\)-fold iterated base-two logarithm with a fixed lower cutoff.

\begin{theorem}\label{thm:main}
Exact distances from \(s\) and a shortest-path tree on the reachable vertices can be computed in deterministic worst-case time \(O(m+n\fourlog n)\). Each tree edge is an original input edge, and unreachable vertices receive distance \(+\infty\).
\end{theorem}

The time is linear for \(m=\Omega(n\fourlog n)\) and \(O(n\fourlog n)\) for \(m=O(n)\).

\paragraph{Previous work.}
Dijkstra's label-setting method~\cite{dijkstra} with Fibonacci heaps~\cite{ft} takes \(O(m+n\log n)\) time. Thorup obtained deterministic linear time for positive integer lengths on the word RAM~\cite{thorup}. Pettie and Ramachandran developed comparison--addition component hierarchies for real lengths~\cite{pr}. For real-weighted undirected graphs, Duan, Mao, Shu and Yin broke the sorting bound~\cite{dmsy}. Kadria and Roditty subsequently improved the logarithmic factors~\cite{kr}. Gholami and Hajiaghayi obtained expected \(O(m+n\log\log\log n)\) time~\cite{gh}. Our metric preprocessing builds on their owner decomposition and inward/outward hierarchy. The new bound follows from deterministic grouping, a count of independently initialized scales, and an amortized analysis of propagation.

\paragraph{Algorithm overview.}
\begin{samepage}
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item Contract zero-length edges in the source component. Mark \(Q\) in a minimum spanning tree and compute distances to \(Q\).
\item Group unmarked vertices by distance to \(Q\). Add marks to obtain \(H\), find nearest hosts, and split the remaining vertices into bodies of size less than \(t\).
\item Build an ordered hierarchy of callbacks. At each callback, admit offers by its current time interval and process the least admitted physical distance first.
\item Solve each body from its exterior entries and recover the tree along tight original edges.
\end{enumerate}
\end{samepage}

A shared witness bounds all radii in the lower body of each upward edge that requires a budget. This yields \(O(1+n/k+n/t)\) independently initialized scales.

For the correctness proof, let \(d_x=\dist(s,x)\) and \(r_x=\dist(x,H)\). On each tight edge or required transfer from a nearest host, the increase of \(\Phi(x)=3d_x+2r_x\) is at least the length of the step. Every such sequence has length at most five times the distance between its endpoints.

\paragraph{Running time.}
Take \(T=\Theta(\log^{(3)}n)\), \(L=\Theta(\fourlog n)\), and \(k=t=2^L=\Theta(T)\) as specified in Section~\ref{sec:primitives}. Let \(q\) count the independently initialized distance scales.

\begin{center}
\begin{tabular}{@{}p{.39\linewidth}p{.55\linewidth}@{}}
\toprule
Stage & Worst-case total time \\
\midrule
Input reduction and spanning tree & \(O(m+nL)\)\\
Two nearest-mark computations & \(O(m+n\log(2+k))\)\\
Ordered vertex grouping & \(O(m+n\log(2+t))\)\\
Metric and schedule construction & \(O(m+n[L+\log(2+k+t)]\allowbreak{}+q[T+t+\log(2+k)])\)\\
Propagation and local shortest paths & \(O(m+n\log(2+t))\)\\
Shortest-path tree recovery & \(O(m+n)\)\\
\bottomrule
\end{tabular}
\end{center}

The scale count satisfies \(q\le1+2\lfloor n/t\rfloor\), so the total initialization cost is \(O(n)\). Propagation charges constant amortized time per offer, with additional work summed over the bodies.

\section{Ordered grouping with shared witnesses}\label{sec:grouping}

\begin{theorem}[Ordered grouping]\label{thm:grouping}
Let an undirected graph have \(N\) vertices, \(a\) edges, and a totally ordered vertex set. For even \(t\ge2\), a deterministic algorithm constructs a partition into bags of size less than \(t\) and selects at most \(2\lfloor N/t\rfloor\) input vertices. For every bag \(B\) with an edge \(xy\) satisfying \(x\in B\), \(y\notin B\), and \(x<y\), it assigns a single selected vertex \(c_B\) such that \(\max B\le c_B\le y\) for every such edge. The algorithm takes \(O(a+N\log(2+t))\) time and \(O(a+N)\) space.
\end{theorem}

Equal input keys are ordered by vertex identifier. All witnesses are actual vertices, so forgetting the identifier gives the corresponding weak numerical inequalities.

\paragraph{Grow a region.}
Start an unassigned vertex in a FIFO queue and in one block with interval \([{-}\infty,+\infty)\). Store each assigned vertex's block. While scanning the adjacency list of \(x\), admit an unassigned neighbor \(y\) if it belongs to the current interval of \(x\). Append \(y\) to that block and the queue. When a block reaches \(t\) members, sort them, record the first vertex \(p\) of its upper half as a purchased witness, and replace \([l,h)\) by \([l,p)\) and \([p,h)\). Reassign the member pointers immediately. Read the current pointer at each incidence, including the incidence following a split. Exhaust the queue before choosing another seed. Each member \(x\) retains its block's final interval \([l_x,h_x)\).

\begin{lemma}\label{lem:interval}
If adjacent vertices \(x<y\) belong to different final blocks, either \(h_x\le y\) or \(x<l_y\le y\). Every finite interval endpoint is a purchased vertex.
\end{lemma}
\begin{proof}
Final intervals of a single region are disjoint, so in one region \(h_x\le y\). For different regions, the endpoint scanned by the earlier region encountered an unassigned neighbor and rejected it. If the scanned endpoint was \(x\), its upper boundary was at most \(y\). If it was \(y\), its lower boundary exceeded \(x\). Subsequent splits only shrink the interval. Every finite boundary was introduced by a split.
\end{proof}

\paragraph{Assign one witness to each bag.}
Scan the edges once and let \(y_x\) be the least higher neighbor of \(x\) outside its final block, when one exists. Choose \(p_x=h_x\) if \(h_x\le y_x\), and \(p_x=l_{y_x}\) otherwise. Lemma~\ref{lem:interval} gives \(x<p_x\le y_x\le y\) for each higher neighbor \(y\) of \(x\) outside its block. Within each final block sort its members and all its chosen \(p_x\)'s. Assign a member \(v\) to the first chosen price at least \(v\), or to the last bag with boundary \(+\infty\) if none exists. A merge of the two sorted lists makes these assignments.

\begin{proof}[Proof of Theorem~\ref{thm:grouping}]
All members of a bag are at most its boundary. If \(xy\) rises across final blocks, the boundary of the bag of \(x\) is at most \(p_x\le y\). If the edge stays in one block but crosses bags, the first boundary at least \(x\) is strictly below \(y\). Thus any bag requiring a witness has a finite purchased boundary.

A region that split into \(b\) terminal blocks made \(b-1\) purchases and contains at least \(bt/2\) vertices. An unsplit region purchases nothing. If any region split, summation gives at most \(\lfloor2N/t\rfloor-1\le 2\lfloor N/t\rfloor\) purchases. Each edge is scanned once from each endpoint. A successful admission permanently assigns a previously unseen vertex. Each split sorts and redistributes \(t\) members. Across all final blocks the sorted lists contain at most \(2N\) entries, with fewer than \(t\) in any one list. These bounds give the stated time and space. One may refine each bag into the connected components of its induced subgraph. Every internal edge survives this refinement, and its old boundary serves each resulting component.
\end{proof}

\section{Computational primitives}\label{sec:primitives}

The size parameters and all addresses are discrete. The constructions act on real weights by comparison and addition. They cover singleton bodies, high-degree trees, zero-length links and bodies with several roots.

\subsection{Integer parameters}

For integers \(z\ge1\) let \(\ell(z)=1+\lfloor\log_2z\rfloor\). Set \(a_0=n+2\), \(a_{i+1}=\ell(a_i)\) for \(0\le i<4\), and take \(T=a_3\), \(L=a_4\) and \(k=t=2^L\). Then \(T<t\le2T\), \(t\) is even, and \(\log_2t=L\). For fixed \(i\), rounding the first \(i\) logarithms changes their lower-truncated composition by \(O(1)\). In particular \(T=\Theta(\log^{(3)}n)\) and \(L=\Theta(\log^{(4)}n)\). Compute the four bit lengths by doubling in \(O(\log(n+2))\) time. If \(q\le1+2\lfloor n/t\rfloor\), then \(qt\le t+2n\le4n+4\).

Fill the tables for bit lengths and powers of two in one pass through the integer indices. The breakpoints \(1,2,4,\ldots\) give constant-time lookups of \(\lfloor\log_2 v\rfloor\). The fixed tests \(v\le 2\lceil\log_2(v+2)\rceil^{64}\) and \(v\le(32C')^{16}\) only need a saturated answer once their right side exceeds \(v\). Use a constant number of words for fixed powers, or precompute integer powers of all possible log lengths, saturating at the largest input size plus one, using \((\log(n+2))^{O(1)}=O(n)\) total setup. In the large branch the exact selected cutoff is below \(v\), so it fits in one word. A fixed dyadic multiplier \(2^j\) of a real price uses repeated addition charged at the already enumerated sparse name or vertex. The large outer shell uses the \emph{integer index} \(p_0=\log_2K=O(t+\log k)\) and precomputed real doubling entries. A \(K^2W\) test reads offset \(2p_0\) in that table. All cardinalities, indices and counts are polynomial in \(n+m+2\) with fixed exponents, so the stated \(O(\log(n+m+2))\)-bit control words, or a fixed tuple of such words, suffice.

\subsection{Ancestor queries and virtual trees}

Check whether the vertices share a root before querying their lowest common ancestor (LCA). A temporary auxiliary root may connect all trees for integer DFS preprocessing. For vertices in different trees, use the recorded order of their roots.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Take the depth sequence of a full rooted tree Euler traversal. Consecutive depths differ by \(\pm1\). Between the first visits of two vertices, a minimum-depth visit is their LCA. For a sequence of length \(N\), divide into blocks of \(s=\max(1,\lfloor\log_2N/4\rfloor)\) entries. Encode each block by its \(s-1\) increment signs. For each shape and possible left endpoint, a single prefix-minimum scan fills all right endpoints. The table has \(O(2^s s^2)=O(N)\) entries. Store each actual block's absolute minimum, then the minima of the intervals of \(2^j\) consecutive blocks at all starting blocks, by the two-halves recurrence. There are \(O((N/s)\log N)=O(N)\) entries for sufficiently large \(N\). Handle bounded \(N\) by direct scanning. A query combines the two partial blocks and the two power-of-two blocks covering the whole middle interval. A short final block can keep its true length and absolute minimum. Repeated minimum values can use any stable occurrence.
\item
  To find the ancestor at specified smaller depth in constant time, postorder-mark a vertex once its accumulated unclaimed subtree size reaches \(s'=\max(1,\lfloor\log_2N/8\rfloor)\), passing zero upward. Each mark pays for \(s'\) fresh vertices, and every remaining connected component of unmarked vertices has size less than \(s'\). Record its top vertex, its marked parent if there is one, its ordered rooted shape and a local preorder-position map. Enumerate all balanced-parenthesis strings of length at most \(2s'\). There are at most \(O(4^{s'})\) candidate strings. For each valid shape precompute the ancestor of every local preorder position at every permitted ascent. Even cubic work per shape gives \(O(4^{s'}(s')^3)=O(N)\). The lookup for an ascent staying within an unmarked component is now constant. An ascent leaving it jumps immediately to its top's marked parent and subtracts the exact depth difference. An ascent from the unmarked component containing the global root cannot leave that component upward.
\item
  For each marked vertex use a global DFS depth stack to record its ancestors at distances \(2^j\). There are \(O((N/s')\log N)=O(N)\) such entries. Also partition the whole tree into disjoint longest-child ladders by selecting at each vertex a child of greatest downward \emph{height}. Extend each selected path above its top by at most its own original length, or to the root, and store its vertex array. Marked and unmarked vertices participate equally in these ladders. Total original length and extension storage and construction are linear. For a residual ascent \(d>0\) from a mark, take its recorded jump of length \(h=2^{\lfloor\log_2d\rfloor}\) to \(y\). There is a descendant of \(y\) at distance \(h\), so the longest-child ladder through \(y\) has at least \(h\) downward edges from \(y\). Its upward extension therefore reaches the remaining \(d-h<h\) edges even when the answer lies above that ladder's original top. Direct array indexing finishes the query. To obtain the child of \(A\) containing descendant leaf \(z\), ask for the ancestor of \(z\) at depth \(\operatorname{depth}(A)+1\).
\item
  For each actual (soft body, root) pair group and order its relevant leaves by the global DFS rank. Add the LCAs of consecutive leaves and deduplicate. The LCA of any two original relevant leaves appears in this closure, since when their immediate LCA children differ, some consecutive relevant leaves straddle such a child boundary. Link the resulting nodes by a DFS-order stack, using the global entry/exit intervals for the ancestor test. The stack always contains exactly the open relevant ancestors. This gives at most twice the number of relevant leaves and all exact old relevant LCA units. Multiple roles at the same base retain separate role/record IDs. Sort per body in \(O(b\log(2+b))\), or sort the global integer tuple (body, root, rank) once by stable counting sorts. The total over a body is measured by its actual \(b\) addresses, even if most are in different roots. Allocate each root structure by its own size. Doubling tables on virtual trees take \(O(b\log(2+b))\) time and space across roots. Each threshold search for the highest affordable ancestor takes \(O(\log(2+b))\) comparisons.
\item
  Within the resulting physical tree, direct LCA of two fixed addresses plus the child-below-ancestor routine suffices to access the ongoing actual stack frame and one of its two frontier endpoints in constant time. Geometric micro-nodes containing solely passive tickets need no physical frame. Their first common ancestor with a different real observer is a genuine common physical node, or the explicitly separated same-base case. Never sort real calendar units to carry out an integer DFS or ancestry query.
\end{enumerate}

\subsection{Graph and priority queue operations}

Adjacency arrays store both incidences and the original ID of each undirected edge. Two stable counting passes by vertex ID group parallel endpoint pairs in \(O(m+n)\) time. Depth-first and breadth-first searches use a visited array and a per-vertex incidence cursor. They read each incidence once. For strongly connected components, record finishing times in a depth-first search of the directed graph. Search its transpose from unvisited vertices in decreasing finishing time. In the acyclic graph of strong components, a crossing edge \(C\to D\) implies that the largest finishing time of \(C\) exceeds that of \(D\). If \(C\) is reached first, the search finishes \(D\) before leaving \(C\). If \(D\) is reached first it cannot return to \(C\). Thus each transpose search, after previous components have been removed, visits exactly its starting component. Queueing zero-indegree components gives a linear-time topological order.

When an auxiliary routine calls for linear-time selection, partition into groups of five, sort each group of constant size, recursively select the median of their medians and partition around it. At least \(3s/10-O(1)\) of the \(s\) items lie on each side, counting the pivot-side inequality inclusively. The recursion into the group medians and one remaining side has total input size at most \(9s/10+O(1)\). Its linear nonrecursive work therefore sums to \(O(s)\). Ties can use stable IDs or a three-way partition. Sorting a size-\(t\) block instead already suffices for the ordered grouping time bound.

For a minimum spanning tree, compare weight and edge ID lexicographically. The least edge crossing a cut belongs to the resulting unique tree. Adding it to a tree that omits it makes a cycle with another edge of the cut, whose exchange improves that tree. The largest edge on the tree path between any endpoints is at most every original edge joining them by the same exchange. These two facts justify the safe Prim extractions and the bottleneck substitutions below. In a nonnegative-length search, tentative labels are feasible walks from the seeds. An unsettled vertex with least tentative label has its correct price, since an improving path would first enter the unsettled set through an edge from a settled vertex and would already have supplied a no-larger offer there. The argument also applies to Dijkstra stopped at a deadline once all exterior offers through that deadline have arrived.

For the handled priority queues used in these routines, store heap-ordered trees and a list of their roots, with parent, child and sibling pointers, a degree, a loss bit at each nonroot, and a minimum-root pointer. Insertion appends one singleton root. Meld splices two root lists. A decrease violating the parent order cuts the node to the root list. Mark the first nonroot ancestor to lose its first child and cut already marked ancestors on their next loss. Stop at a root or at the newly marked node. Mark credit pays for all but one step in this cascade. On minimum deletion promote the children, scan the roots, and pair roots of equal degree with the smaller-key root as parent until all root degrees differ. Update the minimum. Each link reduces the potential given by the number of roots by one, paying for the scan together with the final distinct degrees. Section~\ref{sec:online} proves the exponential degree tail, hence maximum degree \(O(\log(2+s))\) in a queue of size \(s\), and handles deletion and reporting of specified batches. Scaling the root-count and marked-node potentials by absolute constants gives constant amortized insertion, melding and decrease, with \(O(\log(2+s))\) amortized minimum deletion. The charges sum to deterministic worst-case total time over each complete algorithm. Raw keys and real weights never serve as array indices.

\section{Marks, budgets and small bodies}\label{sec:marks}

First search the component of \(s\). Contract each connected component of zero-length edges and discard quotient loops. Preserve each crossing incidence's original ID and endpoints. Every original walk projects to a quotient walk of no larger cost after internal steps are deleted. Each quotient path lifts with exactly its cost by joining consecutive endpoints through zero-length paths. Thus quotient distances are exactly the common original distances in the zero components. If the quotient has a single vertex, the distances and a spanning tree of its zero component already give the answer. Continue on the positive reachable quotient.

\subsection{Four passes on original edges}

Order edges lexicographically by length and original identifier. In a truncated Prim pass stop a growth when it meets a previously scanned tree, exhausts its frontier, or exceeds \(B\) distinct boundary vertices. A selected edge is the least edge of its cut and lies in the fixed minimum spanning tree. An unfinished growth with more than \(B\) boundary vertices charges more than \(B\) incidences to its scanned vertices. Across the pass each original edge pays at most twice. A connected graph with \(e\) edges therefore has at most \(1+2e/B\) components after contraction. Charge each discarded frontier handle to its stored oriented incidence from this growth. Distinct handles have distinct targets, so these charges are disjoint within the growth. Each extracted vertex costs \(O(\log(2+B))\) beyond its adjacency scan.

Use the three thresholds \(a_3,a_2,a_1\) from Section~\ref{sec:primitives} and finish by unrestricted Prim. The first pass costs \(O(L)\) per extraction. Each later pass costs \(O(B)\) per extraction for the immediately preceding threshold \(B\), when at most \(1+2m/B\) vertices remain. The deterministic total is \(O(m+nL)\). Keep the selected original edges at contraction.

For integral merge classes, use union by rank and full path compression. Parent ranks strictly increase, and at most \(n/2^r\) vertices attain rank \(r\). Divide the ranks at \(a_4,a_3,a_2\) and at the maximum rank. Charge at most a constant number of band crossings to each find. At the remaining steps, except the last, compression replaces the current parent by a vertex of larger rank. Charge \(O(na_4)\) steps to the lowest band. For a higher band starting at \(a_i\), the upper endpoint is \(O(2^{a_i})\) and at most \(n/2^{a_i}\) vertices occur, so its total charge is \(O(n)\). The cost is \(O(1)\) per operation plus \(O(nL)\) over the instance.

\subsection{Marking whole components}

\begin{proposition}[Hard hosts and budgets]\label{prop:hard}
From a marked set whose deletion from the spanning tree leaves components of size less than $k$, the algorithm constructs a hard set $H$, a partition of the soft vertices into bodies of size less than $t$, and positive budgets $b_x\le r_x/H_0$. Every soft cross-body candidate edge with lower endpoint $x$ and higher endpoint $y$ has $b_y\ge64 r_x$ and $r_y>(M/2)\max_{z\in B(x)}r_z$. The resulting comparison-scale forest has $O(1+n/k+n/t)$ independent starts.
\end{proposition}

Let \(u(x)=d(x,Q)\) be the first computed distance to the marks. Inspect candidate edges \(xy\) with \(u(x),u(y)>0\) and \(w\le 4G_0\max(u(x),u(y))\), where \(G_0\) is a fixed large constant. Find their undirected near-components using only edges with endpoint ratio at most a fixed \(A>8\) chosen larger than the later comparability constants. Premark all vertices in each near-component of size at least \(k\). Apply Theorem~\ref{thm:grouping} to the remaining candidate graph with the total order \((u(x),x)\). Its bags have fewer than \(t\) members and it purchases at most \(2\lfloor n/t\rfloor\) true old prices. Each crossing has one of those prices between its endpoints, at least as large as every price in its lower bag.

Choose a fixed \(M\ge64\) with \(M>2H_0\). Premark the whole old near-component of each purchased site. For each original candidate edge crossing median bags, let \(P=u(c_{B(x)})\). Premark the whole old near-component of either endpoint whose value belongs to \([P/M,MP]\). Let \(H\) contain every premarked site and the old \(Q\). A newly premarked small near-component has either a bought member or a member whose old price is within \(M\) of a bought member. Its internal near tree has successive ratios bounded by \(A\). Thus every such component links to one of the at most \(2\lfloor N/t\rfloor\) true positive old-price roots. The \(g\) large near-components are disjoint from the \(N\) vertices passed to grouping. Since \(k=t\), we have \(gt+N\le n\). Each large component pays for one start, so the number of independent starts, including the common floor, satisfies \(q\le1+g+2\lfloor N/t\rfloor\le1+2\lfloor n/t\rfloor\).

For a surviving vertex \(v\) set \(r(v)=d_G(v,H)\). The old marks belong to \(H\), so \(r(v)\le u(v)\). Along a path of length less than \(u(v)/2\), the \(1\)-Lipschitz function \(u\) stays strictly between \(u(v)/2\) and \(3u(v)/2\). Each edge on this path has length below \(u(v)/2\), and its endpoints have positive old prices within a factor three. Thus every edge stays in the same original near-component. A path starting at a surviving vertex cannot reach a marked vertex this way, because whole near-components were marked. Hence \(u(v)/2\le r(v)\le u(v)\).

For a surviving cross-bag candidate \(x<y\), the whole lower bag has \(\max_B u\le P\le u(y)\). Both endpoints survived the proximity test, so \(u(x)<P/M\) and \(u(y)>MP\). Consequently

\[
 M r(x)<P,\qquad r(y)> (M/2) P\ge (M/2)\max_{z\in B\setminus H}r(z).
\]

Give \(P\) to \(y\). For each soft site take the largest assigned price and the positive floor \(w_{\min}/(2H_0)\), using the least positive intercomponent edge of the reachable quotient. Taking the maximum is safe because every assignment to \(y\) is below \(r(y)/H_0\). So is the floor since \(r(y)\ge w_{\min}\). Thus \(b_y\ge64r(x)\) on each guarded edge, \(b_y\le r(y)/H_0\) everywhere, and the entire lower body lies well below the higher radius. No multiplicative factor is paid per real incidence since all factors in these comparisons are absolute constants.

An original edge outside the candidate graph has \(w>4G_0\max(u(x),u(y))\) when its old endpoints are positive, hence is strong after hardening. If it touches a hard vertex, its weight is at least the soft radius. A median bag need not be connected by physical edges. Splitting its surviving members into components of the induced original candidate graph preserves every old within-bag candidate edge. The maximum in a refined body can only decrease. True physical execution rows continue to carry their original edge IDs. Every body has fewer than \(t\) sites.

\subsection{Body envelopes}

For a soft body, use the new radii and budgets to define \[
  \beta_x=\max_{r_i\le2r_x} b_i,\qquad
  A(r)=\max_i\{b_i-(r_i-r)_+\},\qquad
  B(r)=\max_i\{8\beta_i-(r_i-r)_+\}.
\] All maxima use sites of this body. Write \(A_x=A(r_x)\) and \(B_x=B(r_x)\). At hard sites all four quantities are zero. Each envelope is nondecreasing and \(1\)-Lipschitz, since each contributing function is. Since \(b_i\le r_i/H_0\) and \(H_0\ge16\), one has \[
 b_x\le A_x\le\beta_x\le 2r_x/H_0,\qquad
 8\beta_x\le B_x\le16r_x/H_0.
\] For the bound on \(A_x\), a point with \(r_i>2r_x\) contributes at most zero. For the bound on \(B_x\), compare each term to \(16r_i/H_0-(r_i-r_x)_+\). Sort body radii once. The envelope for constants \(c_i\) is the larger of the prefix maximum of \(c_i\) for \(r_i\le r\) and \(r\) plus the suffix maximum of \(c_i-r_i\) for \(r_i>r\). Omit an empty side. A second monotone cursor gives the maxima up to \(2r\). Thus all values cost \(O(n\log(2+t))\) altogether.

\section{Distances to marks and rooted quotients}\label{sec:quotient}

\subsection{Distances to the nearest mark}

\begin{proposition}[Exact nearest marks]\label{prop:nearest}
Let $S$ be a minimum spanning tree and $Q$ a nonempty set of marks such that every component of $S-Q$ has fewer than $k$ vertices. Exact distances to $Q$ and an attaining mark for each vertex can be computed in deterministic $O(m+n\log(2+k))$ time.
\end{proposition}

Suppose a minimum spanning tree \(S\) is known and deletion of a nonempty site set \(Q\) leaves tree components with fewer than \(k\) vertices. Such a set with \(|Q|\le 1+n/k\) follows by collecting residual subtree sizes in postorder, marking a vertex whenever its residual reaches \(k\), and adding the source. Adding extra sites preserves the component-size hypothesis. Compute nearest-mark distances both before and after enlarging the marked set.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Let \(b(x)\) be the least bottleneck on a tree path from \(x\) to a mark, and let \(U(x)=d_S(x,Q)\) be the least tree-path length to a mark. Compute both in one postorder and one preorder. Across an edge of weight \(w\), propagate a message \(z\) as \(\max(w,z)\) for the bottleneck and as \(w+z\) for the length. Take minima at a vertex, including a zero message at a mark. To exclude a receiving child, store the two least incoming messages from distinct incidences. These recurrences enumerate a tree path by its first edge. Replacing graph edges by their MST paths preserves bottleneck feasibility, so \(b\) is also the graph bottleneck. For the upper bound, consider the tree components at equal positive level \(b\) joined by edges of weight at most \(b\). Each has an exit to a smaller level, as an attaining path shows. Orient each component toward its exits by breadth-first depth and continue along a downward edge. Level and then depth strictly decrease along these proof paths. Each path has at most \(k\) edges, each of weight at most its initial level. Its length dominates \(U(x)\), giving \(b(x)\le d(x,Q)\le U(x)\le k b(x)\).
\item
  Strict components join equal positive levels across tree edges of weight strictly below the level. A graph edge lighter than the larger endpoint level cannot change that level. Its tree replacement stays strictly below the level throughout, so its two endpoints lie in the same strict component. Every strict component is contained in one component of \(S-Q\) and has fewer than \(k\) vertices. Every edge crossing between strict components has weight at least each positive endpoint level.
\item
  Join adjacent positive vertices for scale comparison whenever the ratio of levels is at most \(8k\). Inside each resulting comparison component start at the smallest actual level and double to make a list of octave boundaries. Locating each child of a spanning tree from its parent's index takes \(O(\log(2+k))\) work. One box for an octave of lower boundary \(h\) holds all vertices with \(h\le b(x)<2h\). Its deadlines run from \(h\) at spacing \(h/4\) until they cover its largest \(U\). Clear the fixed denominator four in comparisons.
\item
  The total number of deadlines is \(O(n)\), although a box can have \(O(k)\). For each nonempty box follow the descending-level proof path of a vertex maximizing \(U\). Its length dominates the last required deadline up to one spacing. Stop just after the first edge on which the level drops by more than \(8k\), or upon reaching a site. Beyond a large drop the remaining arm contributes less than \(h/4\), since its starting level is less than \(2h/(8k)\). Charge each retained step starting at \(v\) by \(b(v)/h\), which dominates \(w/h\). The simple arm visits \(v\) at most once. All charged visits to \(v\) lie in its comparison component, with one witness per octave even when several strict components share a box. Since \(b(v)<2h\), summing the geometric series over these octaves gives at most four per vertex. A box uses at most three records plus four times its normalized charge. There are at most \(n\) positive boxes, so the total is at most \(3n+4(4n)=19n\), or \(20n\) including zero boxes.
\item
  Within a comparison component, times \(h(4+j)\) in fourfold units are exactly orderable by integer octave and mantissa. The octave exponents use \(O(n\log(2+k))\) consecutive local indices and the mantissas use \(O(k)\) integers. Equal times share barriers. A graph edge reaching a different comparison component has larger endpoint level greater than \(8k\) times the smaller one. The smaller box's last deadline precedes the larger box's first. Linking just these boxes across the edge makes a DAG, since every such constraint strictly increases actual time. Its integer topological order needs no comparison of unrelated real scales.
\item
  Seed each positive vertex with its arm upper bound and scan the sites' outgoing edges. Process boxes at their deadlines. Activate just those strict components with an eligible candidate and exhaust Dijkstra up to the current deadline inside each. The deadline which first covers a predecessor's exact distance costs at most \(h/4\) delay. This is strictly less than the length of an outgoing true cross-component edge of positive weight. Its correct offer precedes the successor's true arrival and the corresponding box order respects this precedence. A final portion of a shortest path lying in a single strict component is found by its local heap. This gives correctness by induction on the scheduled deadlines and local heap order. An arbitrary high-degree vertex scans all its edges only when settled.
\item
  A box mailbox can avoid a logarithmic fee per edge. Pad the conceptual list of deadlines to the next power of two and schedule only its real prefix. Use the maximal dyadic subdivisions of the unprocessed suffix of the padded list. Split the leftmost subdivision until its next deadline is exposed. Each record holds its subdivision and list handle. Compare a decreased price to the last deadline in the preceding subdivision, or to the current deadline for immediate admission. A nonmoving decrease needs one test. Traverse a left link only when that boundary was passed. For a subdivision \(B\), use potential \(2\operatorname{height}(B)+\mathbf{1}_{B\text{ is a right child}}\). Redistribution into either child lowers it. The maximal suffix subdivisions increase in height from left to right, except for the two leftmost siblings while exposing a deadline. A move across this equal-height pair goes from the right sibling to the left, lowering the potential by one. Repeat the last deadline on the conceptual padded suffix and discard it after the last real slot. Tag each receipt by its vertex and generation. On a split or a leaf visit, detach the entire bag. Discard stale receipts, forward current receipts to children, and at a leaf visit each represented strict component once. Each such visit settles a previously pending witness. Each inspection is charged to the creation of its receipt. Thus each vertex incurs \(O(\log(2+k))\) moves and divisions, plus constant work per decrease. Fibonacci queues within the strict components give the same logarithmic vertex cost. Following tight original edges from all sites supplies an attaining site and edge witness for every vertex.
\end{enumerate}

This proves \(O(m+n\log(2+k))\) deterministic total work per call. The size bound applies to components of \(S-Q\).

\subsection{A coarse dictionary with explicit detours}

\begin{lemma}[Deterministic distance dictionary]\label{lem:dict}
On $p$ roots with $M_0$ positive requests, each certifying a walk of its stated length, assign each request $e$ an attained name $\lambda_e\le w_e$. There is a walk between its ends of length at most $P\lambda_e$, with $P=O(\Lambda^{10})$ and $\Lambda=\lceil\log_2(n+2)\rceil$. The construction uses $O((p+1)\Lambda^{11})$ names and $O(M_0+(p+1)\Lambda^{23})$ time.
\end{lemma}

For a loop at \(x\), use the least request price with first endpoint \(x\) and the empty walk. Order each remaining endpoint pair by vertex ID. Two stable counting passes place equal pairs consecutively in \(O(p+M_0)\) time and space. Scan each run once for its minimum and store its run index at every original request. Let \(M\le p^2\) be the number of remaining representative requests.

\begin{itemize}
\tightlist
\item
  Build a permanent minimum spanning forest by the four passes of Section~\ref{sec:marks}. For disconnected inputs, add one temporary star with all its keys ordered after the request keys, then discard it. The maximum edge on each forest path is the true endpoint bottleneck throughout the construction. Sort the forest edges and use their merger tree for constant-time bottleneck queries. Write \(\Gamma\) for the smallest power of two at least \(4p\). From the sorted tree weights start a band at the smallest uncovered weight \(a\), covering all weights below \(\Gamma a\). Within this band contract weights below \(a/\Gamma\). The two endpoints of every request assigned to the band have different contracted images. Assign each request to the band of its tree-path bottleneck using one merger-tree LCA. Bucket these queries by the integer band identifier. Sweep the thresholds \(a/\Gamma\) in order, joining the sorted tree edges as they enter. Two finds per request return its contracted images. Union by rank and full compression cost \(O(M+p\log(2+p))\) over \(M\) requests. Each traversed pointer either reaches the root or permanently increases its parent rank. Every used image meets a tree edge with weight in the band window. A tree edge meets only constantly many such windows, so there are \(O(p)\) images over all bands.
\item
  For a support graph with \(u=p+|E|+2\), its contracted band subgraph need retain only crossing edges with weights in \([a/\Gamma,\Gamma^2a]\). The total size of these band subgraphs is \(O(u)\). For an endpoint pair of this band, the full support distance \(D\) and contracted distance \(d'\) satisfy \(a\le d'\le D\le d'+a\). Indeed a tree path already costs less than \(\Gamma^2a\), and the internal tree paths needed to lift a simple quotient path occupy mutually disjoint contracted clusters. Their combined length is less than \(p(a/\Gamma)<a\). If \(d'<a\), the lifted route has every individual edge below \(a\), contrary to the bottleneck.
\item
  Let \(v,e\) be the vertex and edge counts of the band subgraph. Put \(J=1+2\log_2\Gamma\). For each test scale \(\delta=a2^j\) create a partition of graph diameter at most \(B\delta\) per piece, with \(B=O(J\log u)\) a common power of two. For a set \(U\) still needing a suitable partition, give vertex \(x\) mass \(1+\deg(x)+c\mathbf1_{x\in U}\), choosing a power of two \(c\) with \(v+2e\le c|U|<2(v+2e)\) in that band. Repeatedly grow a ball in the remaining graph until the layer between radii \(i\delta\) and \((i+2)\delta\), for even \(i\), has at most \(1/(12J)\) of the inner mass. Remove the middle ball and flag the affected \(U\) vertices in that layer. Growth takes \(O(J\log u)\) layers. Disjoint inner balls and the extra mass at \(U\) guarantee at most \(|U|/(6J)\) flags in a partition. At an unflagged vertex the entire radius-\(\delta\) ball of the full band graph lies in its piece. Take the first removed part meeting any hypothetical violating path to establish this last assertion. Truncated Dijkstra with the degree term in the mass bounds all adjacency scans for each partition.
\item
  Intersect the partitions from coarse to fine to form one rooted tree of cells. At least \(5|U|/6\) of the vertices have padding simultaneously at all scales. Assign each its resulting tree and repeat on the remaining vertices, still partitioning the full graph. At most \(O(\log u)\) rounds suffice. For an ordered pair, the LCA in the first endpoint's assigned tree gives a scale \(\delta_j\) and estimate \(Z=2B\delta_j\) with \(D\le Z\le4BD\). The least test scale covering \(d'\) is at most \(2d'\). Padding says the two endpoints already coincide there and at every coarser scale, while the actual common cell gives the diameter bound. Thus a query takes constant time and reports a power-of-two multiple of its own permanent band bottom. The total build allowance is \(O(u(1+\log u)^6)\).
\item
  Give each contracted vertex separate incoming and outgoing clones, grouping each incidence list into chunks of at most \(d\), the least power of two at least \(\Lambda^4\). The two endpoint slot indices divide requests into \(d^2\) deterministic matching batches, over \(O(p+M/d)\) clones. Begin the physical support with the permanent MST. Write the common-cell scale as \(a2^j\), so \(Z=2B a2^j\). Fix a power of two \(K=O(\Lambda^6)\) as specified below. Fail the request exactly when \(a2^j>K w_e\). Subtract the exponent of \(K\) from \(j\). A negative result passes since \(w_e\ge a\). Otherwise one comparison with a stored multiple of \(a\) decides the test. Every success has a support route of length at most \(2BK w_e\). At failure, \(a\le w_e<\Gamma^2 a\) because the endpoints share the coarsest tested cell.
\item
  Among failures of a batch and one band-octave, keep a sparse unweighted spanner of \(O(v)\) actual requests with \(O(\log p)\) hops for every failed request on the same \(v\) contracted vertices. Grow a breadth-first ball to the first radius whose next layer is at most the ball's size, retain its tree and one incidence to every next-layer vertex, delete the ball, and repeat. A physical lift charges less than \(a\) at each intervening contracted cluster. Every failure thereafter has an actual support route of at most \(Q_0 w_e\), \(Q_0=O(\Lambda)\). At most \(O(p\Lambda)\) real requests are added per batch, so the final support size is \(O((p+1)\Lambda^9)\).
\item
  Linear scans suffice to locate the octaves of failed requests. In any degree-\(d\) graph of ordered matching batches on \(v\) clones, more than \(2v\lceil\log_2 v\rceil\) edges force an edge having a prior path with \(O(d\log v)\) hops. Repeatedly cut a side with at most twice its cardinality crossing edges, charging removed edges to the smaller side, which halves each time. Some surviving block with edges has all smaller-side cuts larger than twice the side size. Remove its last matching. The remaining graph has external neighborhoods larger than \(|X|/d\) for every smaller side. Two breadth-first balls from the endpoints of a last-batch edge grow to intersect within \(O(d\log v)\) steps. Apply this argument separately at each band-octave just to the failed requests. Each earlier failed edge has a route of length at most \(2Q_0w_e\). Joining consecutive routes, including the two endpoint connections, costs less than \(a\le w_e\) per junction. The resulting earlier route has length at most \(C d(1+\log p)^2w_e\) for an absolute \(C\). Choose \(K\ge2C d(1+\log p)^2\). Such a route gives \(D\le K w_e/2\), hence \(2B a2^j=Z\le4BD\le2BK w_e\), contradicting failure. The local factor \(B\) cancels. Summing the resulting component counts over all octaves bounds all failures by \(O((p+M/d)\Lambda^2)\). Their \(O(\Lambda)\) localization fee fits the stated time.
\item
  Requery the representatives on the final support. In one pass, store the least request price for each pair of band and common-cell exponent. All requests in the slot have the same estimate \(Z\). Let \(B_*\) be the largest partition factor over all builds. Every request acquired a route of length at most \(\max(2B_*K,Q_0)w_e\), which all later supports retain. At the slot minimizer this gives \(Z\le4B_*\max(2B_*K,Q_0)\lambda=O(\Lambda^{10})\lambda\). Every request in that slot has a support route of length at most \(Z\). At most \(O((p+1)\Lambda^{11})\) estimate entries accrue. Across \(O(\Lambda^8)\) batches the build time is \(O((p+1)\Lambda^{23})\). The raw passes over original requests total \(O(M_0)\).
\end{itemize}

In the application each physical host pays unit mass for itself and the constant number of private roles for every customer. Postorder mass groups of size at least \(\Lambda^{64}\) cost disjoint mass. Adding the branch points of the minimal tree through the selected hosts at most doubles their number. Each unmatched component has bounded mass, even if a single selected host has arbitrarily many customers, because separate customer stems meet only at that host. Thus \(p=O(1+n/\Lambda^{64})\), and the dictionary costs \(O(M_0+n)\). The additive polylogarithm for bounded \(p\) is absorbed since \(\Lambda^{23}=O(n)\).

\subsection{Exact rooted bare quotient and lifting}

Let \(B\) be a graph with nonnegative edge lengths, \(N\) vertices, \(M\) edges, a given MST \(F\), and root \(a\). Suppose each component of \(F-a\) has fewer than \(h\) vertices. In the intended graph old owners have been identified at \(a\). Assigning a cross-owner edge its original weight plus its certified owner correction makes the retained owner tree a true MST. This follows from the bottleneck cycle test, applied to a same-owner tree path or two separate owner arms to the common root. A route to the common root yields a valid route back to the vertex's own physical owner by reversing the chain of certified owner changes. This conclusion allows horizontal edges between different branches of \(F-a\).

Mark \(O(1+N/k)\) vertices of \(F\) including \(a\), using the same postorder rule. Identify them temporarily, compute an MST of that identified tree multigraph and undo the identification. The remaining fine forest has exactly one mark in each tree. Let \(U(x)\) and \(\beta(x)\) be its arm length and bottleneck to that tree's mark. \(U(x)\le k\beta(x)\). For every crossing edge of weight \(w\), both fine arm bottlenecks are at most \(w\). Contract each fine tree, keeping the bare weight \(w\) and actual endpoints on every edge. Contracting connected tree subtrees turns \(F\) into a tree \(T_K\), and the bottleneck cycle test proves \(T_K\) is an MST of this quotient \(K\). Deleting its root leaves each component within one component of \(F-a\). Hence it has fewer than \(h\) vertices, although \(K\) may have edges joining those components.

The fine quotient requires an exact rooted-distance primitive on \(z=O(1+N/k)\) vertices with a given small-branch MST. It uses only the lower-level two-iterated-log local geometry and the elementary ordered calendar. Its construction has the following three steps.

\begin{itemize}
\tightlist
\item
  Contract zero components in a nonnegative quotient, preserve the rooted tree, and handle the root separately. At a positive nonroot vertex put \(r_v=\max T_K[a,v]\) and \(R_v=\operatorname{len} T_K[a,v]\). Then \(r_v\le d_v\le R_v\le h r_v\). Join adjacent vertices whose intervals \([r_v/4,4R_v]\) intersect. In each comparison component build a local doubling grid with summed length \(O(z)\). Delete tree edges whose windows are disjoint. At the root of each resulting piece, either the parent is the physical root or its \(R\) is below \(r/16\), so \(R\le17r/16\). At an internal tree step, the entering edge has length at most the new bottleneck, which is at most \(16R_{\mathrm{parent}}\) by overlap. Thus \(R\) grows by a factor at most 17 per step. The octave span of a tree piece is \(O(1+|\mathrm{piece}|)\). Joining pieces across intersecting intervals adds their spans, which proves the linear total. From a known neighboring grid position one finds \(r_v\), the strict successor of \(R_v\), and a width \(q_v\) with \(32q_v\le r_v<64q_v\) by binary search among \(O(1+\log h)\) neighboring indices, for \(O(1+\log\log(h+4))\) comparisons.
\item
  Calendars of widths \(q\) in a comparison component have \(O(z)\) actual cells in total. In a tree piece rooted at \(x\), a vertex of that width has \(R_v\le R_x+\sum_{e\in F[\mathrm{piece}],\,w_e<64q}w_e\). For a fixed edge the sum of \(w_e/q\) over all relevant doubling widths is bounded by a constant, and the same holds for the root term. Let internal atoms join endpoints across edges lighter than \(2\max(q_u,q_v)\). Their levels and widths agree, and their MST replacement paths remain in that same atom, whose size is consequently below \(h\). Inter-atom edges in the same comparison component have \(w\ge q_u+q_v\), so the target cell for every offer starts strictly after the sender's cell. For edges crossing comparison components use two precomputed endpoint barriers. Let \(E_u\) be the strict dyadic successor of \(R_u\) and let \(L_v=32q_v\). Extend each nonempty width calendar to the next dyadic endpoint of its horizon, at most doubling the cell count up to a constant. Disjoint endpoint windows in the low-to-high orientation give \(16R_u<r_v\) and hence \(R_u<E_u\le2R_u<r_v/8<L_v\le r_v\). Add a precedence arc from completion at \(E_u\) to the barrier before service beginning at \(L_v\). All such arcs strictly increase actual time, as do local dependencies between distinct time barriers. Merge coincident times within each comparison component. A topological sort therefore suffices. The low endpoint's correct price is available by \(E_u\), before the high endpoint can be served. The reverse edge costs at least \(r_v>R_u\) and cannot improve \(u\). Use the known dyadic indices for both barriers, at constant cost per cross-component edge.
\item
  In a fixed atom \(Y\), stage the ordinary two-log local ordered hierarchy once and cap its height at \(q\) using the tree edges of weight below \(2q\). Take each later exterior offer at the fixed entrance without reconstructing the hierarchy. The local static cost sums to \(O(M+z[1+\log\log(h+4)])\). Component-wise chronological order and the admissibility of every local shortest suffix give exact distances. For linear administrative handling, group atoms of a fixed tree piece and width by DFS preorder of one representative. Consecutive representative tree distances sum to at most twice the sum of tree edges \(<64q\) in the piece. Open an atom only when a candidate is due and bound its lifetime by its opening value plus internal spanning-tree length. A registered neighbor offer can bridge to the next representative via those two actual costs and is padded to at least the next cell boundary. Charging empty interval probes to these gaps and to internal tree lengths gives \(O(z)\) cell visits. Each local calendar unit is at most the outer width. Splitting local execution across an outer boundary therefore visits a given local cell at most twice. Fixed-depth blocking of split--findmin contributes \(O(z[1+\log^{(4)}(z+16)])\) across all splits, with constant work per raw decrease. Section~\ref{sec:ordinary} constructs the local hierarchy and gives the calendar and split--findmin operations used here.
\end{itemize}

Finally use a tight-edge traversal from \(a\) in the bare quotient to select a shortest-path tree. Only its \(z-1\) edges are lifted, replacing each selected crossing edge \(xy\) by the two actual fine arms and its actual edge. If \(V(f)\) is the bare quotient distance to a fine mark and \(S_f\) is this lifted distance, then \(V(f)\le S_f\le(2k+1)V(f)\) edge by edge. Write \(J(x)=d_B(a,x)\). Quotient projection gives \(V(f(x))\le J(x)\), while \(U(x)\le k\beta(x)\le kJ(x)\). The actual upper bound \(A(x)=S_{f(x)}+U(x)\) thus satisfies \(J(x)\le A(x)\le(3k+1)J(x)\). Computing \(A\) need not materialize an expanded walk per query. The true \(J\) is used in Lipschitz proofs, while \(A\) is computed and may jump across individual edges.

Here \(h=O(\log^{64}(n+2))\), so \(1+\log\log(h+4)=O(T)\). Charging this amount to \(O(1+n/k)\) fine quotient vertices costs \(O(n+T)\). Both exact nearest-site computations cost \(O(m+nL)\) and the sparse dictionary costs \(O(m+n)\). The rooted quotient uses the ordinary local solver constructed in Section~\ref{sec:ordinary}. It is independent of the later physical propagation.

\section{Local ordered hierarchies}\label{sec:ordinary}

\begin{proposition}[Local hierarchy]\label{prop:ordinary}
For a positive undirected atom of $v$ vertices and $e$ edges, an ordered directed representation preserving shortest-path entries can be built in deterministic $O(e+v[1+\log\log(v+4)])$ time. It has $O(v)$ states and $O(e+v)$ arcs. With timely exterior seeds, evaluating its hierarchy takes constant work per raw decrease plus $O(v[1+\log^{(4)}(v+16)])$ over its splits and clock visits.
\end{proposition}

A local atom is an undirected positive-length graph with \(v\) vertices and \(e\) edges. Its entrances may receive exterior offers at different times. We build one ordered hierarchy with constantly many copies per vertex, then reuse it for every entry.

\subsection{Constructing the local states}

Use the lexicographically perturbed order (weight, original edge ID) for MST decisions. A truncated Prim pass grows a new tree from each still unscanned vertex. Each retained edge is the least edge of its current set's cut and is in the same lexicographic Kruskal tree. Stop on reaching an already scanned tree, on exhausting the boundary, or when the heap of distinct boundary vertices exceeds \(B\). Every independent unfinished growth with a nonempty boundary charges more than \(B\) edges to their already scanned endpoints. Each original edge can pay at most twice. One pass leaves at most \(1+2e/B\) contracted components of a connected atom. Fibonacci heaps give constant amortized decreases and \(O(\log(2+B))\) per extraction before the cutoff. Use \(B=\lceil\log_2(v+2)\rceil\), followed by unrestricted Prim. The total time is \(O(e+v[1+\log\log(v+4)])\).

Write \(b=\lceil\log_2(v+2)\rceil^4\) and \(h=b+1\). All \(v\) satisfying \(v\le2b\) belong to a fixed finite set. In that case sort only the MST edges and merge equal edge weights together. For every non-tree edge, its tree path's maximum is at most its weight. The resulting tree already has the required ordering and physical tree-edge certificates. In particular, arbitrary parallel weights do not require a full sort.

For larger \(v\), postorder-mark vertices of the MST \(F\) whenever their unclaimed subtree count reaches \(b\), and add branch points of the minimal subtree through those marks. The set \(P\) of selected pivots has size \(O(1+v/b)\) and every component of \(F\) after deleting pivots has fewer than \(b\) vertices and at most two adjacent pivots. On each corridor joining adjacent pivots cut an edge of maximum weight. Each remaining tree has a unique owner pivot. The owner arm from \(x\) has at most \(h\) edges, maximum \(r_x\), and length at most \(hr_x\). The maximum cut edge on the pivot tree path between two owners is denoted \(\sigma\). For any edge \(xy\) joining different owners, \(r_x,r_y,\sigma\le w_{xy}\). The original MST path either passes along the arm or leaves its corridor through the maximum edge. Within one owner a change of radius also requires \(w_{xy}\ge\max(r_x,r_y)\). Cache actual owner arm lengths and LCA tree distances.

Discard an edge heavier than its actual tree detour. A shortest path cannot use it. Call an edge between different owners \emph{macro} when \(w\le v^3\sigma\). The binary products for this test are paid per distinct corridor name, whose count is \(O(v/b)\). Other edges are radial and have \(w\le3h\max(r_x,r_y)\), by the two arms and the crossing pivot tree. Let \(K\) be the least power of two at least \(8h\). In radial near-components where adjacent positive radii are within a factor \(K^2\), group radii by powers of \(K\) starting at the attained minimum of that component. A tree traversal traverses at most two shell boundaries per edge, so its real arithmetic is \(O(e+v\log K)\).

For every positive point, keep inward and outward states, each with its current or adjacent shell. Inward remembers the minimum previously seen shell and outward remembers the maximum. Edges falling within the same two-shell window retain both directions in that state. Crossing the recorded extreme resets to the destination's native shell. Far radial edges run downward in the inward phase or upward in the outward phase. A vertex may switch from inward to its native outward phase at zero expense. Pivots have separate inward and outward states. Macro edges from every legal tail reset to the native inward head. After deleting macro edges, the bidirectional blocks condense to a DAG because actual shell bases strictly decrease in the inward phase and increase in the outward phase, with phase switches in only one direction.

Every ordinary shortest path lifts edge by edge from its native initial state. Indeed let \(M\) be the maximum edge or radius on a radial subpath. If both endpoint radii are at most \(M/K\), that subpath costs at least \(M\). This follows directly for a maximum edge and from the radius-change inequality for an internal maximum radius. Every crossing radial edge has its pivot-tree bottleneck strictly below \(M/v^3\). Thus an alternative original route through the two arms and intervening pivot tree costs at most \((2h/K+1/v^2)M<M\), a contradiction. Split the radial section at its minimum radius. Before that minimum any later radius is at most \(K\) times an earlier radius, and afterwards any earlier radius is at most \(K\) times a later one. On a run in one local grid this allows only the native and adjacent shell. An edge crossing between different grid origins by a factor greater than \(K^2\) must descend before the minimum or ascend afterwards, and resets the local memory. This argument applies to every radial subpath of an optimum. Reset at macro crossings and concatenate. Every lifted walk still consists of original steps or zero phase switches.

For scale-independent execution we need a small ordered hierarchy, although many directed edges have distinct weights. For each state \(z\), compute the cheapest macro weight able to reach it along a macro-free suffix, and analogously able to leave it. Propagate these values on the macro-free block DAG. Call their maximum \(B_0(z)\). Repeat with the bottleneck of the entire suffix or prefix, including the macro edge, giving \(\theta(z)\) as the maximum of the two resulting values. Within one bidirectional block, propagating arbitrary entrance bottlenecks only needs a minimum spanning tree and a postorder/preorder pass in which the candidate from entrance \(u\) is the maximum of its seed and the tree-path bottleneck to \(z\). For a finite value we have \(r_z\le\theta(z)\) and \(B_0(z)\le\theta(z)\le3hK^2B_0(z)\). For the upper bound concatenate witnesses for the ordinary forward and backward macro costs at \(z\). Between the two macros all inward shell bases weakly decrease and all outward bases weakly increase. Each interior radius is at most \(K^2\) times the larger macro endpoint bound, and each radial edge costs at most \(3h\) times that radius maximum. A macro of price \(B_0\) gives an actual corridor name \(\sigma_z\le\theta(z)\le3hK^2v^3\sigma_z\).

The \(O(v)\) merge events consist of the true block MST edges, links from finite states to the shadow of their owner with threshold \(\theta\), and adjacent owner links at actual corridor cut weights. At any threshold these events give exactly the SCCs of the directed state arcs, restricted to true states. At available corridor cut edges, travel from a pivot outward along its arm, cross the cut macro and travel inward to the adjacent pivot. Both directions exist. Any SCC containing a macro lies in one such pivot core and a state belongs to that core precisely when both directional bottlenecks are affordable. A macro-free SCC belongs entirely to one bidirectional block and is recovered by its block MST edges. This argument applies independently with strict and inclusive inequalities.

To realize the events efficiently, use the lowest shell bottom \(s_U\) occupied by each block \(U\). Its positive radii are between \(s_U\) and \(K^2s_U\), and block edge weights are at most \(D s_U\), \(D=3hK^2\). Block MST forests joined by edges strictly lighter than a chosen \(t_U\in[s_U/2,s_U]\) have constant owner and radius in each component, and cannot cross the original pivot-deleted tree components. Each such component has fewer than \(b\) vertices. Sort its own tree edges exactly. Over all these components this costs \(O(v\log(2+b))\). If the component were temporarily contracted, this cannot merge two previously different macro SCCs at a smaller threshold. At thresholds below its common radius no available macro reaches it, and its whole bidirectional block remains one macro-free DAG vertex before the within-block refinement.

For a block with a finite state choose the state of smallest \(\theta\) and its true corridor name \(\sigma\). If \(v^{10}s_U<\sigma\), all its tree edges together have weight below \(\sigma/2\), after increasing finitely many small base cases. This block can finish its own internal mesh before its first attachment. A block with no finite state also needs only its own mesh, of \(O(1+\log D)\) cells down from its actual range. For the other blocks, group by the actual \(\sigma\) and find the cutoff \(v^{10}s_U\ge\sigma\) by deterministic median partition. The expensive binary product is paid only \(O(\log v)\) times per distinct name, with total \(O(v+|P|\log^2 v)\) work. Each name's supporting window from the minimum of its aligned \(s_U\) and \(\sigma\) up to \(v^{16}\sigma\) spans at most \(O(\log v)\) doublings. Merge overlapping windows and their sub-doubling gaps, sort only their endpoints, and retain a range of grid indices per name. Every needed finite \(\theta\) and every sufficiently large aligned block-tree weight locates its class by binary search in that window, costing \(O(1+\log\log(v+4))\) per state or tree edge. Use the grid predecessor of \(s_U\) for \(t_U\) in aligned blocks and \(s_U\) elsewhere. Stable integer grouping and union/find on known classes then assemble all merger events. For \(Q\) operations, path compression with union by rank has \(O(Q+v[1+\log\log(v+4)])\) cost here. Split ranks into a first interval of length \(\lceil\log_2(2+\log_2 v)\rceil\) and a second interval up to \(\log_2v\). Very few vertices enter the latter. The fixed number of intervals gives constant crossing cost per query.

At an internal node of bucket height \(a\), the directed arcs cheaper than \(a\) yield an acyclic child quotient by the strict SCC characterization. The children can be joined by true physical edges below \(2a\) by using the inclusive SCC above the bucket. Obtain the adjacent-child physical spanning tree by searching the explicitly allocated arc list at its LCA. These are physical metric certificates. They do not add reverse relaxation arcs. All state copies and directed arcs are constant per original vertex or edge. At a cutoff \(q\), flatten all levels of height at least \(q\), retaining the smaller maximal subtrees. A new height-\(q\) parent has an acyclic cheap-edge quotient because any cycle would cross a highest original divergent parent or root. The supplied original spanning tree with edge weights below \(2q\), and zero physical links between copies of a single vertex, supply a true connecting tree for these children. The native entrance can then accept any subsequent exterior seed. Route any internal shortest suffix through the preserved states and send external edges from all legal exit copies.

\subsection{Evaluating an ordinary ordered hierarchy}

The evaluator takes a finite forest with nondecreasing heights upwards, actual carrying arcs, acyclic strict-light child quotients, forward root relationships, and true undirected metric certificates connecting the children of each internal node \(X\) by a tree of edge lengths \(O(h_X)\). The unknown physical distances are 1-Lipschitz on this certificate graph. Every selected ordinary shortest path has an arc-by-arc lift as above. External seeds are admissible upper bounds and arrive in time for their target cells.

Join all the local certificate trees at their true leaf endpoints. The resulting forest \(F\) restricts to a connected tree below every internal node. Store \(S_X\), the sum of descendant original node heights and certificate edge lengths. This dominates the entire descendant metric diameter. Let \(s_X=C S_X\), with \(C\) an absolute fixed reserve. Link a child \(X\) to its parent \(P\) in the scale table when \(h_P\le4s_X\). Start one doubling table at the least height per connected group, assigning \(\nu_X\) the largest entry not exceeding \(h_X\). Traversing a linked tree edge can locate a child's index from its parent's by scanning downward. Each crossed grid value \(g\) costs one unit, which can be spread over the child's descendant mass in proportion to \(4C/g\). Along the ancestors of a fixed piece of mass the charge decays geometrically, including between two tables, because the unlinked parent height exceeded four times the entire previous subtree reserve. This gives linear total preparation. Flatten equal-unit parents and children. Surviving ancestor units grow by factors of at least two. Consequently \(\sum_X(1+s_X/\nu_X)=O(v)\). A child and parent in the same table have aligned power-of-two units. Otherwise \(2s_X<\nu_P\). Strict-light child DAGs survive the equal-unit flattening, by projecting a supposed cycle to its highest former child quotient.

Order the \(d_X\) children of \(X\) topologically while bounding distances between consecutive representatives. Traverse it by DFS, beginning each new DFS root in the static certificate-tree preorder of its representative. On a first entrance through a selected DAG arc, choose the actual head leaf as that child's representative. Inspect outgoing arcs in circular certificate-tree preorder of their tails, starting at that representative. Reverse finish order is a legal topological order. Traversing the DFS tree and returning along chosen arcs costs \(O(d_X\nu_X)\) at \(X\). The relevant true clock connection for each such arc has length \(O(\nu_X)\). In a child, visiting tails in circular preorder costs at most twice its spanning-tree mass. Successive roots form a subsequence of one preorder and cost at most \(2s_X\) in sum. Hence actual two-way distance upper bounds \(g_X(i,j)\) for consecutive ordered children can be computed with \[
 \sum_X\sum_{i,j\text{ consecutive}}g_X(i,j)/\nu_X=O(v).
\] For each discovery arc, cross its actual short certificate and return on that same certificate. Inside a child traverse its certificate subtree in circular preorder of the tails, returning to the entry representative before recording the finishing time. Connect consecutive DFS roots in the static preorder. Record the accumulated walk length at each finish. Consecutive differences give the required gap bounds in reverse finish order. LCA and tree root distances evaluate segments inside certificate subtrees. Use integer tail ranks to order the cyclic sweeps in linear time.

When a descendant has a first eligible finite offer \(z\), open the node \(X\) for an interval of lifetime at most \(s_X\). Its permanent cap \(z+s_X\) covers all its physical true distances. Inherit any smaller cap of an ancestor. Scan children in their topological order in each half-open cell of width \(\nu_X\), including the applicable permanent cap in the cell that contains it. Select the local origin at \(z\) if the whole lifetime fits before the parent boundary, or by stepping back in units of \(\nu_X\) from the parent's nominal boundary to the last step not exceeding \(z\). This takes \(O(1+s_X/\nu_X)\). The aligned case keeps later parent boundaries aligned. In the unaligned case \(2s_X<\nu_P\), so the child expires before the second following parent boundary. In the bare-quotient application, a fixed exterior width \(q\ge\nu_X\) may pause this scan. It retains the nominal local cursor. The final physical execution uses the native calendar and its permanent caps. Each nominal cell can meet at most one interior boundary of that fixed outer width.

Order all hierarchy leaves by DFS. Across all opened nodes, their maximal unopened child ranges are pairwise disjoint intervals of this one global order. Keep their pending keys in one split--findmin structure. A raw decrease changes one leaf handle. On opening a child, split its entire leaf interval out at its two endpoints and reuse that interval for its initial child range. At most two cuts are needed per opened child. An attained minimum identifies its child by the child-below-ancestor query. When the pivot is interior, finish its left residual interval before serving it so the next child in the current sweep is always the earliest one. Store unopened ranges and opened children in one list. The former ranges expose their least pending key. Upon an eligible minimum in child \(i\), split that range immediately before and after \(i\) and resume the current sweep in order. To the representative of each adjacent surviving range's boundary child \(j\), offer \(\max(b,z+s_i+g_X(i,j))\) where \(b\) is the current nominal right boundary. This is an admissible upper bound and cannot act in an already swept part of this cell. A new range incurs at most \(O(1+(s_i+g_X(i,j))/\nu_X)\) probes before this candidate activates it or the node expires. Each gap is charged at most twice and each opened child receives at most \(O(1+s_i/\nu_X)\) parent visits. With the preceding sums the administrative work is \(O(v)\). Ordinary relaxation uses actual arc weights. On a lifted tight path, the first still unprocessed tight step either comes from an earlier cell, or is a strict-light edge from an earlier child rank of the current cell. Its exact offer is in time. Apply this argument to the last entry into each current atom and descend through child ranks. The permanent caps cover the true distances needed, so some copy of each reachable vertex emits the true distance and no copy emits a smaller value. Final distances select the minimum over the copies. Recovery follows equalities in the original graph.

For the data structure on unopened intervals, use segment blocks for split--findmin. A balanced binary interval tree represents a current interval by its maximal contained dyadic pieces. Each leaf knows its piece and each piece its interval. A decrease updates the leaf, piece and current interval minima in constant time, because keys only decrease. At a cut, reassign touched pieces and affected member leaves. Each moved leaf drops one piece height when a piece is physically divided. There are \(O(\log v)\) pieces to reassign per split. Thus all splits cost \(O(v\log v)\) above constant work per query and decrease. Replace the base array by consecutive blocks of length \(\lceil\log_2(v+1)\rceil\), using a proxy for each intact block and at most two endpoint fragments per current interval. Once split, a block's proxy leaves the intact interior. The lower structure supplies its two fragments. The upper split cost is \(O((v/\log v)\log v)=O(v)\). Repeating a fixed three such blockings gives \(O(Q+v[1+\log^{(4)}(v+16)])\) total cost for \(Q\) queries or genuine decreases, with no multiplicative logarithm on repeated input edges.

The resulting evaluator works with arbitrary timely exterior seeds. In a rooted bare quotient all such seeds arrive in the cells prescribed in Section~\ref{sec:quotient}. The construction and split--findmin bounds above give the stated quotient time.

\section{Building the execution hierarchy}\label{sec:compiler}

\begin{proposition}[Schedule construction]\label{prop:compile}
The algorithm builds an ordered forest on the positive source component with \(O(n)\) role copies and \(O(m+n)\) directed rows. The forest admits every required source word at the prescribed barriers and supplies two-sided clock certificates with an absolute distortion factor. For \(q\) independently initialized scales, the construction takes time \[ O\bigl(m+n[L+\log(2+k+t)]+q[T+t+\log(2+k)]\bigr). \]
\end{proposition}

Work in the positive source component after zero contraction. There are \(N=O(n)\) base roles and \(M_{\mathrm{rows}}=O(m+n)\) physical rows. A soft site \(x\) has an attaining nearest hard host \(q_x\), distance \(r_x>0\), and budget \(b_x\le r_x/H_0\). At a hard site set \(q_x=x,r_x=0\). Keep the four base types \(I,E,H,J\) separate, with true clock projection \((q_x,\sigma)\), where \(\sigma=0,-16\beta_x,+16\beta_x,-B_x\), respectively. Original operations are directed, while their support distances must be certified in both directions in the undirected graph. Throughout this construction, two-sided planning edges and shadows support a forest and its metric. The final execution registers only the correctly typed original directed raw and scalar rows.

On a physical row \(x\to y\) write \(w\) for its physical length and \(s_e=r_x+w+r_y\) for its natural support. The host-to-low-site hook has \(w=r_y\). Let \(t_e\) be its permitted old backward barrier. For an arbitrary body edge take \(t_e=\epsilon s_e\). For a regular edge, use the maximum of its prescribed narrow L/R delay, \(\epsilon r_x\) and \(\epsilon r_y\). Strong edges include \(\epsilon w\) in that delay, and nonstrong edges reaching the radius sum include \(\epsilon(w-r_x-r_y)\). Hence \(t_e\ge\epsilon w/3\) there. A sub-sum guarded edge and a true hook have \(s_e\le4\max(r_x,r_y)\). Thus \(s_e\le A_0t_e\) with an absolute \(A_0\). All clock metrics and outer threshold supports can be scaled down by one sufficiently large fixed dyadic constant \(D_*\). Keep this distinct from the protected-word distortion \(C_*=O(t)\), which grows.

\subsection{Edge delays and address adjustment}

A hard vertex has radius, budget, and budget envelope zero. A soft vertex \(v\) uses the actual within-body envelopes \(\beta_v,A_v,B_v\) defined in Section~\ref{sec:marks}. Its receiving clock roles \(E,J\) are front roles. Its late clock \(H\) and its incoming physical slot \(I\) are rear roles. The combination allowance of a soft role is \(\epsilon r_v\). At a hard role it is zero. Use fixed dyadic constants with \(\epsilon\) sufficiently small relative to \(\epsilon_0\), \(\epsilon_0\) sufficiently small relative to \(\alpha=1/64\), and \(H_0\) sufficiently large. Take \(M>2H_0\) with \(M\ge64\). Section~\ref{sec:physical} gives the inequalities used to choose the remaining fixed constants.

For an operation \(h\to x\), set \(a=r_h\) and \(b=r_x\). Let \(R_h,L_x,E_h\) be the indicators of a late soft tail, a front soft head and an early soft tail, respectively. The table gives the working delay \(\lambda\). Test the strong case first, using the fixed constant \(G_0\). An ordinary hard contact is strong or reaches the radius sum. A sub-sum regular edge between bodies has the budget on its higher-radius endpoint \(z\) specified in Section~\ref{sec:marks}.

\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.47\linewidth}p{.47\linewidth}@{}}
\toprule
Directed operation & Working delay \(\lambda\) \\
\midrule
Strong, \(w\ge G_0(a+b)\) & \(\epsilon w\) \\
Remaining \(w\ge a+b\) & \(\epsilon[(w-a-b)+R_h a+L_x b+E_h\beta_h]\) \\
Sub-sum edge between bodies with higher-radius endpoint \(z\) & \(\epsilon\max(b_z,R_h a,L_x b)\) \\
Host-to-\(H_x\) hook & \(\epsilon\beta_x\) \\
\bottomrule
\end{tabular}
\end{center}

The initial allowed barrier is \(t_e=\max(\lambda,\epsilon a,\epsilon b)\) for these rows. A within-body step uses its full natural support with the fixed small factor. The tables use the physical weights and actual identifiers. The program lists all allowed roles. For a nonstrong positive-sum edge \(w=(w-a-b)+a+b\) guarantees \(t_e\ge\epsilon w/3\). For sub-sum edges \(s_e=w+a+b<4\max(a,b)\) and for a hook \(s_e=2b\). These inequalities give an absolute support factor.

Perform the following adjustment on the constructed native addresses before the finer placement of Section~\ref{sec:physical}. For every legal same-root pair whose backward barrier exceeds \(\lambda\), assign its actual least common ancestor to an endpoint whose allowance covers that barrier. Such an endpoint exists by the definition of \(t_e\). It must be a front tail or a rear head because a rear tail's and a front head's own allowances are already included in \(\lambda\). Each assigned endpoint retains its highest assigned ancestor. Move a front endpoint to the front of its retained ancestor and a rear endpoint to the rear. Keep the original address as a physical anchor. Front and rear lists are flat lists of children in the existing certificate order, as described in Section~\ref{sec:online}.

For one regular pair, contract all subtrees of unit at most \(\lambda\) temporarily. A rear tail cannot move later across a remaining boundary and a front head cannot move earlier across one, since each such allowance is at most \(\lambda\). A front tail or rear head moving in the other direction preserves an already forward pair. For a formerly backward pair at a higher boundary, at least one endpoint moves to the appropriate extreme of its old least common ancestor or above it. The other endpoint cannot move against that change past this boundary. Thus each regular pair now runs forward or has barrier at most \(\lambda\). Cross-root permission keeps its original root order. Each role's movement has unit at most its own allowance. Consequently a body step whose native barrier was at most \(\epsilon s_e\) still has an absolute multiple of that barrier for Section~\ref{sec:physical}. The old physical anchors and traversal of the flat lists pay for the real gaps as in Section~\ref{sec:online}.

For the tight external physical entry \(h\to x\) write \(T_h\) for the proved sender deadline. Relative to \(d_x-b\) its available margin before the adjusted barrier is \(d_x-b-T_h=(w-a-b)+(d_h+a-T_h)\). On a nonstrong sum-reaching edge an early high sender has \(d_h+a-T_h=8\beta_h\), a low late sender has at least \((1-\alpha-32/H_0-O(\epsilon_0))a\), and a hard sender has zero. The respective row delay to \(I_x\) fits these margins. A strong edge supplies a fixed fraction of \(w\) even for a high late sender. On a budget descent \(w-a-b\ge-2b\), whereas \(\beta_h\ge b_h\ge64b\). On a budget ascent the total possible deficit is at most \(2.1a\), whereas \(b_x\ge64a\). The subsequent late-tail movement of unit \(O(\epsilon_0a)\) is paid by the low or strong margin, or on an ascent by \(b_x/8\). This gives \(T_h+\mu(h,I_x)\le d_x-b+e_x\) with \(e_x=b_x/8\) only on an ascent and zero otherwise. A direct front head receives an additional \(\epsilon b\) term covered by its high lower bound, and a later rear placement improves the incoming order. The exact passive tickets, terminal receipts and high-site physical sends use Section~\ref{sec:physical}.

\subsection{Reference graph and independent scales}

Construct a reference graph \(R\) on actual hard sites. Include the original nearest-\(Q\) route from each hard site \(h\) to its old mark, with its previously computed exact cost \(u(h)\). Include a host-to-host edge of price \(s_e\) for each natural operation with different hosts. Its cost is certified by the two nearest-hard arms and the physical row. This gives \(d_R(h,Q)=u(h)\) because all reference routes lift to physical walks and the exact old spoke remains. For the unrestricted MST and the coarse dictionary, keep one cheapest representative per host pair and pointers from all original rows. Preserve the support and identity of every row for subsequent tests.

First identify \(Q\) and take an MST, then separate the marked roots into their component trees \(F_1\). Take a second MST on the quotient contracting these trees and add its actual edges to \(F_1\). The union is an MST \(F_R\) of the original reference. For a crossing edge the two root-arm bottlenecks in \(F_1\) are at most its price, and all quotient-tree edges on the replacement path are also no heavier. Connect intermediate endpoints within their \(F_1\)-trees through their common marked root. This gives the reference graph's minimax cycle certificate.

Write \(\Lambda=\lceil\log_2(n+2)\rceil\). On \(F_R\) each hard site bears a constant mass for its own roles, and a constant mass for the stems and roles of each soft customer. Postorder seal residual mass at \(\Lambda^{64}\). Add the branching vertices of the minimal tree containing the seal points, and cut one maximum edge from each corridor between neighboring pivots. There are \(p=O(1+n/\Lambda^{64})\) coarse pivots. Every host has an owner and an actual tree arm of bottleneck \(r_0\), length \(R_0\le h r_0\) with \(h=O(\Lambda^{64})\). Deleting coarse pivots leaves branches of \(O(h)\) basic-role mass. A heavy pivot keeps its separate soft-customer stems separate upon deletion. For a reference edge between owners, both endpoint arm bottlenecks and the maximum corridor cut on the pivot path are no larger than the edge.

For each cross-owner reference edge request a physical pivot connection of cost \(R_0(x)+s_e+R_0(y)\). The coarse dictionary in Section~\ref{sec:quotient} returns an actual name \(\lambda_e\) and feasible pivot detour \(d_e=P\lambda_e\) with \(P=O(\Lambda^{10})\). Set \(d_e=0\) for sites with the same owner. A detour lies in \(R\), and its length bounds the intervening corridor bottleneck. At most \(O((p+1)\Lambda^{11})\) distinct names need large real multiples. The naming cost \(O(M+(p+1)\Lambda^{23})\) is \(O(M+n)\).

Use the exact radial cutoff \(d_e\le\eta s_e\), with \(\eta=1/(256t)\). Multiply each coarse name once. Test every original row on its own support. For the radial auxiliary graph, retain the cheapest \(s_e+d_e\) among the rows of each host pair that pass this test, and keep all owner-tree arms. Every admitted row now has a witnessing auxiliary edge of cost at most \((1+\eta)s_e\). A parallel row that failed the cutoff cannot replace this witness. Every coarse cut edge is nonradial. Identify coarse pivots into a root in the retained radial reference and give crossing radial edges the auxiliary cost \(s_e+d_e\) to pay the return to the specific owner. The identified owner-arm tree is an MST by the bottleneck test. Let \(J(h)\) be the exact distance to its root in this auxiliary graph. It bounds a physical walk to \(h\)'s own owner, satisfies \(r_0\le J\le R_0\), and changes by at most \((1+\eta)s_e\) along each retained reference edge. Compute the available arm upper bound \(A_h\) by the rooted bare-quotient construction to obtain \[
 J(h)\le A_h\le D J(h),\qquad
 \max(S_f,r_0(h))\le A_h\le(k+1)\max(S_f,r_0(h)),\quad D=3k+1 .
\] Here \(S_f\) is the one lifted shortest-tree-arm length per fine mark, and there are \(O(1+n/k)\) such marks. Exact \(J\) in the top graph is an analytical Lipschitz quantity. The graph compiler uses available \(A_h\).

The input of the wide shell builder is a forest of actual positive numerical prices with \(O(N)\) members, \(q=O(1+n/k+n/t)\) independent roots, and a \(k^{O(1)}\) bound on the ratio along each forest edge. Here is the count. Let \(b_R(v)\) denote the old \(F_1\) root-arm bottleneck, and \(M_v\) the maximum second-quotient tree edge along the path to coarse owner \(a\). By routing intermediate \(F_1\) segments through their roots, \[
 M_v\le r_0(v)\le\max(b_R(v),b_R(a),M_v),\qquad
 b_R(a)\le\max(r_0(v),b_R(v)).
\] If \(r_0(v)>b_R(v)\) it is either an actual \(b_R(a)\) or a second-quotient tree edge weight. There are only \(p+|Q|-1\) such names. Otherwise \(r_0(v)\le b_R(v)\le u(v)\). If \(0<r_0(v)<u(v)/(2k)\), the physical expansion of the arm edges connects \(v\) with \(a\) below its original site bottleneck \(b_Q(v)\), since \(u(v)\le k b_Q(v)\). All such \(v\) for one \(a\) share one strict original component of size less than \(k\). Thus at most \(kp=O(1+n/k)\) exceptions cost a root. The other positive \(r_0\)'s have a known \(2k\)-ratio link to their old actual \(u\). Hard-site old \(u\)'s run along old near-component trees. Each large component pays one root, and a newly hardened small component has a member within the fixed guard factor of an actual previously bought closure price. There are \(O(n/k+n/t)\) independent such prices. Positive \(S_f\)'s may each pay a root, and \(A_h\) links to the larger of \(S_f,r_0\) with ratio \(k+1\). All budget extrema persist as a pointer to an actual bought price or the shared positive floor. Zeros are handled separately throughout.

\subsection{Wide shells and the top near graph}

For each soft site put \(f_x=128\max(\beta_x,\Gamma_x)\), where \(\Gamma_x=\max_{r_i\le2r_x}\beta_i\) over its own soft body. This is an attained existing price times a fixed constant. \(16\beta_x,B_x\le f_x\le r_x\) when \(H_0\) is a sufficiently large absolute constant. Use \(f=0\) at hard sites. On initially radial nonstrong original site steps build a directed envelope network as follows. Comparable positive radii (within a fixed factor \(G\)) give both directions. Disparate radii point high to low. Soft-hard contacts point to the hard endpoint, and allow a soft site to consult its own hard host. A hard endpoint is a terminal for this envelope computation. Let \(Z_x\) be the maximum reachable abstract seed \(J(q_i)+f_i\). Choose \(G\) and strong threshold \(G_0\) as large fixed constants. A simple within-body subpath has fewer than \(t\) steps, each able to increase radius by at most \(G\). A cross-body directed step enters a whole sealed body whose maximum radius is a fixed small fraction of the previous high radius. Consequently an attaining path has total natural support \(O(t G^t)r_x\), and \[
 J(q_x)\le Z_x\le J(q_x)+F r_x,\qquad F=O(tG^t).
\] Compute \(\widehat Z_x\) by substituting the actual seeds \(A(q_i)+f_i\) and propagating attained maxima on the SCC condensation of this explicit directed graph. Then \(Z\le\widehat Z\le DZ\) and \(\widehat Z\) points to one actual seed. The sum \(A+f\) links to the larger positive summand with ratio at most two.

If \(2DA(q_x)\ge\widehat Z_x\), set \(g_x=f_x\). Otherwise set \(g_x=\max(f_x,\min(\widehat Z_x,r_x))\). At hard sites take zero. Each private-stem budget satisfies \(f_x\le g_x\le r_x\). Set \[
 X_x=A(q_x)+2g_x,\qquad r_x^*=\max(r_0(q_x),g_x).
\] One has \(r_x^*\le X_x\le3\widehat Z_x\), \(X_x\le(Dh+2)r_x^*\), and \(\widehat Z_x\le O(DF)X_x\). In the second branch \(\widehat Z\le D(J+F r)\le DA+DF r\) forces \(r\ge\widehat Z/(2DF)\). In particular when the selected \(g\) is the possibly unrelated raw radius \(r\), it has this \emph{known} ratio to \(\widehat Z\) and need incur no separate startup. The broad grid itself is built on \(\widehat Z\), before adding these possibly wider-ratio links.

On every protected word including all its contiguous portions, the actual sum of natural supports is at most \(C_1(V+r_{\rm start}+r_{\rm end})\) with \(C_1=12t\) as shown in Section~\ref{sec:physical}. \(V=O(d_G(\rm endpoints))\). Consider a radial subword with terminal \(Z\) values at most \(E\). Trim initial weak steps that cannot increase \(Z\), and terminal weak steps that cannot decrease it. Any remaining initial or terminal soft radius is at most \(\chi V\), \(\chi=\max(1/G_0,1/(G-1))\), since an untrimmed edge is strong or goes from a much smaller endpoint to a much larger one when viewed from that end. A hook may be trimmed at the soft terminal. At its hard first point the radius is zero. A strict interior peak above \(E\) survives the trimming. The potential \(\Phi=3d+2r\) increases by at least the cost of each protected step (Section~\ref{sec:physical}). Write \(q_s,q_e\) for the two endpoint hosts and \(r_s,r_e\) for their radii. The triangle inequality gives \[V\le 3(d(q_e)-d(q_s))+5r_e+r_s.\] The host difference is at most \(2E+\eta\sum s_e\), via the endpoint owner arms and the paid owner changes. Since \(r_s,r_e\le\chi V\) after trimming and \(\sum s_e\le C_1(V+r_s+r_e)\), we obtain \[ V\le 6E+[6\chi+3\eta C_1(1+2\chi)]V . \] Take \(G,G_0\) large enough that \(\chi\le1/24\). With \(C_1=12t\) and \(\eta=1/(256t)\), \(3\eta C_1(1+2\chi)\le1/4\). Then \(V\le12E\). A retained subword prefix changes \(J\) by at most \((1+\eta)\sum s_e\). Hence its maximal \(Z\) is at most \(O(F)E\) from the enclosure above. This proves the no-large-interior-peak property for the original radial word and justifies roughly \(\log_2 K=O(t+\log(2+k))\) bits of wide-shell span on \(\widehat Z\). The second macro test only subdivides radial words.

Choose an integer exponent \(p_0\) of that order and use \(K=2^{p_0}\) to index the shells. In each pre-existing short-ratio price tree, start at its least positive real price and double to its largest, with \(2p_0+3\) extra entries. The sum of internal octave spans is \(O(n\log(2+k))\). Round each \(\widehat Z\) down to a stored \(W\), with \(\widehat Z/2<W\le\widehat Z\). Compare \(K^2W\) against its neighbor by one array read. For the actual near edges, connect the price trees and keep one spanning forest of those links, at most \(q-1\) links. Build a common doubling table for each resulting component. Every cross-tree link adds at most \(2p_0\) octaves to the span, and the relative indices of two strictly doubling tables of different origins differ by a common integer shift once one actual table point is located in the other. Group indices in lots of \(p_0\) octaves to obtain wide shells. Total real work is \(O(M+n\log(2+k)+qp_0)\). The affected \(r=g\) link with ratio \(2DF\) is added only for the later fine-grid predecessor propagation.

\subsection{Planning edges, gates and shadow links}

Give different soft sites independent private stems of length \(g_x\) on the reference MST. Give each real role a separate ID on a branch physically accounting for its actual phase. The maximum arm edge remains \(r_x^*\). If a branch is geometrically zero, retaining its semantic identity remains necessary. The source-independent clock metric is the original physical distance between the two hard hosts plus the absolute difference of the two phase offsets. A true regular or interior edge certifies that clock distance up to a fixed constant times \(s_e\).

For a geometrically possible typed original row, the first macro class \(d_e>\eta s_e\) has outer support \(C_0 s_e\). In the radial class, make \(d_e>X_x+X_y\) a second macro class with support \(4d_e\). The other operations take support \(\min\{C_0s_e,\ C_0(X_x+X_y)+d_e\}\). Here \(C_0\) is absolute and chosen to cover the endpoint phases. Both alternatives give actual two-way clock connections. Use the physical original operation and host arms, or the true owner walks covered by \(A\) and the actual named detour. Each support dominates a changed endpoint bottleneck and every intervening corridor cut. The first alternative uses the MST minimax path, the other uses \(r^*\le X\) and the cut bottleneck bounded by \(d_e\). A second-class macro pays both endpoints and cuts because \(X_x+X_y<d_e\). All these quantities can be scaled by the same absolute \(D_*\) so the planning action is no larger than the old approved \(t_e\). Absolute scale has no effect on order. Choose the largest fixed clock-to-support factor over the bounded number of constructions.

Make inward/outward states in the two adjacent actual wide shells. A same-memory near planning edge is available in both directions. Inward decreases its stored low shell or outward increases its stored high shell when necessary. Far edges travel inward when descending and outward when ascending. Each site can switch from inward to its native outward copy. Macro edges reset to native inward heads. Add special directed states for traveling inward along an actual owner tree to its pivot and outward from its pivot with a final return to a native outward state. Store these directions for geometric ordering without transferring raw values along the tree. Macro-free ordinary bidirectional blocks and single tree-special states condense to a DAG because shell bases change strictly in their respective directions outside a block. The no-peak bound allows every selected radial subword to split at its minimum into an inward part and an outward part, using only one of the two admitted shells at each stage. Native restarts at macro crossings preserve actual row identifiers. If the original execution row was one-way, its geometric reverse at equal-memory physical support remains a planning constraint only. Every such additional support edge still projects honestly and pays the same endpoint budgets. It cannot invalidate the local word distortion estimate below.

Give each genuine macro family the least actual macro support in its family as numerical name \(\lambda\), with its achieving ID. In the first family the original numeric name \(\lambda_0\) satisfies \(\lambda_0\le(2h+1)s_e\) and \(s_e< P\lambda_0/\eta\), so actual support values in one family span a factor \(O(Ph/\eta)\). In the second family the support itself is fixed by its name. A macro inserts its price as a forward incoming seed at all legal heads and backward outgoing seed at its allowed tails. An ordinary positive block \(U\) of at least \(h\) sites inserts the true member minimum \(s_U=\min r^*\) in both directions. Compute incoming and outgoing reachable minima \(I(U),O(U)\) by the two passes in the macro-free condensation DAG, with infinity for a missing side. Let \(a_U=\max(I,O)\) and \(j_z=\max(a_U,r_z^*)\). In each ordinary block join by actual edges of support \(w^o<\max(j_x,j_y)\). Their two finite or infinite gates are equal because unequal root-arm bottlenecks both require a support at least their maximum. Each connected atom \(Y\) has a common gate \(g_Y\). A small block is already bounded. In a large block \(a_U\le s_U\), and a cross-pivot-deletion-component edge costs at least both radii. Therefore no such edge is an atom edge. Every \(Y\) consequently has \(O(h)\) physical roles. Its spanning edges are true connection certificates, including when a numerical gate lies above the working threshold.

Build one shadow at each used extended-tree vertex. Link a finite gated state to its own shadow at threshold \(j_z\) with zero \emph{clock} length. Both must have the same phase projection. Place a gate demand at each finite state and a cut-edge demand at each corridor cut endpoint. Propagate the minimum demanded threshold from descendants up each owner tree. For a finite descendant minimum \(b_v\), connect the shadow of \(v\) to that of its parent at threshold \(b_v\) with the tree-edge certificate. Its length is at most its threshold by monotonicity of the tree-arm bottleneck and the source of the demand. Each corridor cut links its two actual endpoint shadows at its own price. Empty shadows without incident links can be dropped. A long path of used shadows must retain its intermediate physical vertices. There are \(O(N)\) links and every threshold is the attained ID of a finite gate or cut.

Fix a strict threshold \(s\). Contract each provisional atom \(Y\) and every shadow link of threshold below \(s\). A pivot core is a component of the corridor cuts below \(s\). An open atom, with \(g_Y<s\), attaches to one such core because its defining edges are below \(s\) and pay every crossed corridor cut. A closed atom has no open gate link. A component made entirely of shadows has no incident planning row. Thus each quotient vertex incident to a planning row is represented by its open core or its closed atom.

Consider a directed cycle of planning rows below \(s\), allowing free changes of representative in a quotient vertex. If it meets a macro or an open gate, the incoming seed bound \(I<s\) propagates forward and the outgoing bound \(O<s\) propagates backward around the cycle. At this point there is also a state of radius \(r^*<s\). A first-class macro crosses owners. Its reference edge pays both host-arm bottlenecks, and \(s_e\) pays both private stems. A second-class macro pays both radii through \(d_e>X_x+X_y\). Along a true row any change of radius is paid. Across a free atom jump the common gate and the two seed bounds preserve \(r^*<s\). It follows that every state on the cycle has open gate. Each true row pays its crossed cuts, so all its states belong to one core. On a cycle with neither a macro nor an open gate, the topological number of the macro-free block is nondecreasing, hence constant. Every row on the cycle then lies within one block and has price strictly below \(s\), which is at most either endpoint gate. It is a defining atom edge. This cycle lies in one atom. In both cases the quotient rows on the cycle are loops. Removing those loops gives a DAG.

\subsection{Global indices for finite gates}

The costly operation is locating a real \(j_z\) in the one shared ordered array of outer threshold classes. A finite \(j_z=a_U\) already has an attained name. For \(r_z^*>a_U\), use the true incoming and outgoing witnesses for \(a_U\), concatenated at this very state. A macro endpoint's rounded coordinate is at most \(S_m\) times its family minimum, by the polynomial spread above and \(W\le O(DF)(Dh+2)r^*\). A large-block seed analogously bounds all its block coordinates by \(K^2S_r\) times that seed, with \(S_r=O(DF)(Dh+2)\). On an inward portion of the witness, shell minima decrease. On an outward portion run the same argument backwards from its terminal seed. An inward tree-special portion can only move down in bottleneck to a pivot. Outward tree-special states have the reverse property. Thus the particular \(r_z^*\) lies between \(a_U\) and \(K^{O(1)}(DFhP/\eta)^{O(1)}a_U\). With \(t=O(T), k=O(T)\) this ratio is \((\log n)^{O(1)}\), even though its logarithm need not be constant. Its window name comes from \(a_U\)'s realized seed.

Sort the endpoints of these windows on true macro family names, the \(O(N/h)\) true large-block seed names, and the coarse cut names. The previous dictionary bounds make this \(O(N)\). Coalesce touching windows and gaps shorter than a doubling. Create one real dyadic progression per merged interval, with endpoint guards only at its boundaries. A single actual input window contains \(O(\log\log n)\) entries in the resulting global array, and any individual octave contains \(O(1)\) entries. Preserve its exact array-index bounds by a sweep. The first price tree member that genuinely needs a lookup uses that physically identified window for \(O(T)\) binary-search comparisons. All other members get their global predecessor indices from a neighbor. After adding the actual selected \(g=r\) links the neighbor ratio is at most \(2^{O(t+\log k)}\). By bounded octave occupancy a binary search in a clipped \(\pm O(t+\log k)\) \emph{index} neighborhood suffices. This includes intermediate prices in gaps and avoids measuring unknown absolute exponents. Sum \(O(qT+n\log(2+t+k))\). The numerical values of the physical phase differences \(B_x\) do not get separate global-price roots. Named \(f_x\) already supplies their stem budget. Copy the attained thresholds of all shadows by index. Assemble successive actual nonempty classes by union/find and integer buckets, retaining the true links of each merger. The stage yields nondecreasing heights, acyclic cheap-edge child quotients, actual connecting certificates of at most two times their bucket height, and a root DAG.

\subsection{Local centers and clock distortion}

For an atom with finite gate take its shared grid bottom \(c\in(g_Y/2,g_Y]\). For an infinite small atom use any finite cap exceeding its internal operation supports. Preserve the actual old defining-tree ports as stubs projecting physically to \(q_x\) and in clock space to \((q_x,\sigma)\). For each base role incident to a short within-atom operation \(s_e/D_*<c\), create an independent active center projecting physically to its original site \(x\), and connect it to its stub by a shoulder of length \(r_x/D_*\). Put every real incidence of that base role at its active center, including external entries and exits. Between the relevant centers the \emph{short original operation} costs \(s_e/D_*\). None of the cheaper outer shortened supports is a center-to-center shortcut. A natural long internal operation may use an explicit directed reset from any legal tail to its native head with price \(s_e/D_*\ge c\), within its actual barrier budget. Assign the old shortened physical defining-tree connections only at the stubs. The cheaper \(g_x\)-stem is adequate for outer clock placement but cannot replace the real private shoulder. Different soft vertices keep distinct centers and stems even if their hosts and phases coincide. For a role without a short internal incidence its stub alone suffices. A zero outer mode switch between different ordinary blocks can connect that role's actual native centers as an external directional constraint with zero clock difference. It is never inserted in a local physical graph at zero physical distance between a soft customer and its distinct hard host.

Every short center-center edge pays both endpoint radii and an original walk. Every shoulder pays the exact site-host displacement in the physical metric and has bounded clock cost. Every stub-defining-tree edge projects to a feasible host walk. Thus any local planning route between two distinct active original sites pays a constant fraction of \(d_G(x,y)+r_x+r_y\). The entire positive selected subword and each contiguous portion have natural cost \(O(t)(d_G(x,y)+r_x+r_y)\). A nontrivial portion cannot return to the same physical original site. This proves \(C_*=O(t)\) quasigeodesicity in the actual local metric, including any extra symmetric metric edges introduced only for planning. Relative clock-to-planning costs, by contrast, are absolute. Repeated visits split at actual atom changes or real long resets, so each new subword starts at the native entrance and preserves its numbered operations.

Here is the finite uniform three-log construction on a positive local planning graph of \(v\) vertices and \(a\) edges, with \(C'\) the least dyadic integer at least \(C_*\). If \(v\le(32C')^{16}\) or \(v\le2\lceil\log_2(v+2)\rceil^{64}\), take the actual MST, sort only its tree edges, and assemble their exact merge tree. All numbered edges remain available and the MST minimax property gives the light-order condition. This costs \(O(a+v[1+\log(2+C')])\). In the second base case the admissible \(v\)'s form an absolutely bounded set.

In the other case use the same pivot-and-corridor construction with \(b_v=\lceil\log_2(v+2)\rceil^{64}\). Prune only numbered edges exceeding \(C'\) times their tree detour. A single-edge subword of a protected sequence could not use a pruned edge. Cache \(C'\)-scaled tree root distances once per vertex, using LCA for each edge. Use the small coarse dictionary on cross-owner physical requests and set a macro when \(w<2C'd_e\). Cache the factor by actual name. Evaluate the radial test on each numbered edge before selecting the cheapest qualifying parallel representative for the auxiliary graph. Identify pivots on the radial graph with costs \(w+d_e\) and obtain its exact root coordinates \(J\) by the rooted small-branch routine. Its own internal two-log calls have distortion one. On radial edges \(|\Delta J|\le(1+1/(2C'))w\). Drop radial edges exceeding \(C'(J_x+d_e+J_y)\), with the products preregistered by vertex and name. Those detours are real and do not realize the protected numbered edge. A peak \(M\) on a protected radial subword with both endpoints below \(M/K\), \(K\ge32(C'+1)\), would require subword length \(S\ge M/2\). The two true owner arms and the sum of the paid pivot changes instead bound its endpoint distance by \(2M/K+S/(2C')<S/C'\), impossible. Build the actual inward-outward shell graph, positive-block gates, shadow links and thresholds as above. Scale products here cost \(O(\log(2+C'))\) per actual vertex or sparse name only, and gate windows have ratio \(C'^{O(1)}(\log v)^{O(1)}\). The graph uses a constant number of copies per vertex and \(O(a+v)\) physical rows.

The remaining local subatoms have \(v'=O(\log^{64}(v+2))\). Use the two-log local primitive of Section~\ref{sec:ordinary}, now for distortion \(C'\). For its large subcase choose corridor size \(h'=1+\lceil\log_2(v'+2)\rceil^4\), retain a non-tree numbered edge whenever \(w\le C'd_F(x,y)\), and keep the macro rule \(w\le(v')^3\sigma\). For radial cross-owner edges \(w\le3C'h'\max r\) whenever \(C'/(v')^2\le1/4\). The wide two-shell rule uses \(K'\ge8C'h'\). An internal peak would have a true tree detour bounded by \((2h'/K'+1/(v')^2)M<M/C'\). The original finite gates now satisfy the local spread bound \(D'=3C'h'(K')^2\le(v')^5\) in the large subcase, by \(v'>(32C')^{16}\), after covering an absolute finite initial range in the base case. Thus the same two-log interval exponents and threshold SCC proof apply. This costs \(O(a'+v'[1+\log\log(v'+4)+\log(2+C')])\). Capping the new hierarchy at the true parent cap uses the atom's actual spanning tree at support below \(2c\) and zero physical links among copies of one planning vertex. All external rows land at their native head and can resume from every permitted copy of a tail. Repeated entries never reconstruct a local graph.

All subatom vertex volumes in one local instance sum to \(O(v)\), all their raw rows to \(O(a+v)\), and there are a fixed number of replication stages. The resulting local cost is \(O(a+v[1+\log^{(3)}(v+16)+\log(2+C')])\). At the top \(v=O(\log^{64}(n+2))\), so \(\log^{(3)}v=O(L)\). The earlier bare-quotient \(O((1+n/k)T)\), wide shell \(O(q(t+\log k))\), and true fine-index \(O(qT+n\log(2+t+k))\) starts are already charged. Thus the original graph to the initial physical forest and concrete old permission rows costs \[
 O\bigl(M_{\mathrm{rows}}+n[L+\log(2+k+t)]+q[T+t+\log(2+k)]\bigr),
 \qquad q=O(1+n/k+n/t).
\] For \(k=t=\Theta(T)\), this is \(O(M_{\mathrm{rows}}+nL)\). Normalization of the ordered forest uses the fixed clock certificate factor \(D_*\), hence \(\sum_X(1+s_X/\nu_X)=O(N)\). The bound uses the absolute physical certificate factor. Sections~\ref{sec:physical}--\ref{sec:output} give the address placement, price propagation and final clock execution.

\section{Propagation along protected paths}\label{sec:physical}

For the proof, fix a shortest-path tree in the positive quotient and let \(d_x=d_G(s,x)\). Let \(q_x\) be a nearest hard host, \(r_x=d_G(x,q_x)\) and \(D_x=d_G(s,q_x)\). For \(\alpha=1/64\), call a soft site low if \(D_x\le d_x+\alpha r_x\) and high otherwise. The algorithm allocates both roles and maintains the current offers, edge and address identifiers, and clock frontier.

A raw price is the length of a source walk to its own physical site. A scalar schedules a real observation. Raw prices traverse original edges. Write \(z(q_x)\) for the raw price at the host of \(x\). The phase baselines at the hard, early, late and sentinel roles are respectively \(D_x,D_x-16\beta_x,D_x+16\beta_x,D_x-B_x\). The hard role has \(r_x=0\). For a remembered band with bottom \(m_j\) put \(P_{x,j}=(m_j-r_x)_+/8\). At the source initialize the raw value and scalar to zero.

\begin{center}
\begin{tabular}{@{}p{.14\linewidth}p{.30\linewidth}p{.50\linewidth}@{}}
\toprule
Role & Key from raw price \(z\) & Action \\
\midrule
Hard & \(z\) & Store the raw value \(z\), send original rows, and wake hosted sites.\\
\(I_x\) & \(z-r_x+A_x/4-P_{x,j}\) & Receive the external entry at its native memory and keep the best entry for the body.\\
\(J_x\) receipt & \(z-r_x+A_x/4-P_{x,j}\) & Retire from its bank, send interior rows, and register compatible ready items.\\
\(J_x\) sentinel & \(z+r_x-B_x\) & At a front visit, read the direct bank and drain the body's ready items in this container.\\
\(E_x\) & \(z+r_x-8\beta_x\) & Read the direct bank or terminal clone, then send its exterior rows.\\
\(H_x\) & \(z+r_x+16\beta_x\) & Read its raw price and send exterior and interior rows. The host can wake it with \(z(q_x)+16\beta_x\).\\
\bottomrule
\end{tabular}
\end{center}

Each directed incidence retains the original edge ID and its allowed tail and head fibers. A true exterior edge into a soft site registers separate writes to \(I\), the direct \(J,E,H\) banks and the exterior seed array. At its first-site callback \(J\) sends its own interior active rows from its own direct bank, even if its separate \(I\) ticket is still live. An interior passive retirement sends \(z_x+w\) to the registered next receipt or the dedicated terminal clone. An active sender can propose a scalar to \(J,E,H\) from its own physical raw or a once-only ready item. The host wake supplies a scalar to \(H\). The separate incoming edge supplies the terminal's raw. For a low sender use \(H\). A high sender may use \(E\) on a nonstrong sum-reaching edge or a guarded descent and \(H\) on a strong edge or guarded ascent. Install all these rows before the unknown high/low choices are used in the proof.

\subsection{A common address for each protected role}

Each maximal portion of a shortest-path tree path within one soft body starts at a site \(x\) reached by an exterior edge. If the portion continues, its first passive raw role is \(I_x\). The same actual external writer can also send its raw candidate directly to the separate native \(J_x\) and the requested end roles at this first site. The first high \(J_x\) reads that direct raw slot. It need not wait for, or copy, the geographically different \(I_x\) ticket. For an interior site on the continuation, the passive receipt and the active sentinel both use the same old \(J\) base. For every requested actual \(E\) or \(H\) at the end, the last positive original edge has a dedicated row ending at that particular terminal's old base. The terminal passive clone is made at that same base. The zero-internal-edge case uses the external writer directly. To restart active propagation at a low site, take its actual \(H\). This requires that site's own dedicated raw receipt and a separate actual scalar from \(q_x\). All candidate sender and receiver combinations have constant size. Different raw slots at one site do not exchange their current values.

These rules give a finite dependency graph. A raw parent or a scalar parent of a required role reaches it by a tight original edge or by the true hook from a hard host to a low site. A receipt and its sentinel at one old base have the same physical site. Thus switching proof parents preserves the following property on every contiguous word.

\begin{lemma}[Protected path length]\label{lem:potential}
Let $d_x=d(s,x)$, $r_x=d(x,H)$, and $\Phi(x)=3d_x+2r_x$. For a tight step or a required low-site hook from $x$ to $y$ of length $w$, one has $\Phi(y)-\Phi(x)\ge w$. Every protected word from $x$ to $y$ has length at most $5d_G(x,y)$.
\end{lemma}
\begin{proof}
On a tight step $d_y-d_x=w$ and $r_y-r_x\ge-w$. On a low hook $r_x=0$, $r_y=w$, and $d_x\le d_y+\alpha w$, so the increase is at least $(2-3\alpha)w\ge w$. Sum along the word and apply the $1$-Lipschitz property of both $d$ and $r$ to its endpoints. On the positive quotient each physical dependency strictly increases $\Phi$.
\end{proof}

Give a tight edge its natural support \(s_e=w+r_x+r_y\) and a hook support \(2w\). Consider any contiguous protected word of physical length \(V\). In a maximal run of same-body tight edges, no physical site repeats, by Lemma~\ref{lem:potential}. Such a run has fewer than \(t\) edges. If its first radius is \(r_0\) and its length is \(S\), then \(r_i\le r_0+S\) throughout the run. Its supports sum to at most \((2t+1)S+2tr_0\). Every run after the first starts at a site entered by another kind of edge. A hard contact, a strong edge, a sum-reaching edge or a hook pays the entry radius from its length. On a guarded edge the larger radius is at most twice the edge length, by the separation of its endpoint radii and their \(1\)-Lipschitz property. Thus the sum of all run-entry radii is at most \(r_{\rm start}+2V\), and the other edges have natural support at most five times their length. Consequently, for \(t\ge2\), \[
   \sum_e s_e \le (6t+6)V+2t r_{\rm start}
                \le 12t(V+r_{\rm start}+r_{\rm end}).
\] In the original local planning graph a positive interior operation is attached to its own old-base center, with a genuine shoulder proportional to its radius. Every planning route between distinct such centers pays a fixed fraction of both endpoint radii, and its length controls the true physical endpoint distance up to a fixed factor. Therefore the selected words satisfy the local quasigeodesic hypothesis with \(C_*=O(t)\) on every contiguous subword. The global radial bound of Section~\ref{sec:compiler} uses this same word estimate with \(\eta=\Theta(1/t)\). Word distortion grows with body size, while the physical clock certificate uses only an absolute factor.

The ordinary shell lifts and the capped local lifts consequently preserve the entirety of every selected word from the native source. On the initial ordered forest let \(\mu_0(i,j)\) be zero in forward order and the LCA unit for a same-root backwards pair. A backwards inter-root move has infinite cost. For operation \(e\) include all semantically valid old address pairs with \(\mu_0\le t_e\). At any fixed finite threshold, contracting its maximal affordable subtrees shows that these pairs are closed under replacing the tail by an earlier copy and the head by a later copy. Let \(f_e(i)\) be the earliest legal head from tail \(i\). It is nondecreasing, and the earliest attainable end of a word obeys \(m(Pe)=f_e(m(P))\). For a semantic role \(v\) set \(\phi(v)\) to the latest among the earliest attainable ends of \emph{all} source-to-\(v\) dependency words. The maximum is attained since the graph is finite and acyclic. Extending a word achieving \(\phi(u)\) by \(e:u\to v\) proves that \((\phi(u),\phi(v))\) is jointly legal. This fixes one base address valid for every incoming and outgoing demand at that semantic role. Each later placement carries that base's ID. The algorithm registers all permitted pairs. The common choice witnesses its correctness.

\subsection{Memory bands and address placement}

Inside a body sort its radii. With current occupied band bottom \(m\), a radius below \(2m\) stays in that band. A radius in \([2m,4m)\) creates the next band at \(2m\). A radius at least \(4m\) starts a new segment at the radius itself. Only a native band and an existing next band of the same segment are admissible memories. Thus when \(j\) is allowed at \(x\), \(m_j/2\le r_x<2m_j\). At most one band is created per vertex even across a huge gap. Dropping between segments from a high remembered band always gives \(m_{\rm old}\ge2r_{\rm new}\).

Forward passive memory follows the path. Active memory is chosen backwards from a terminal's native band. A long edge \(w>4\max(r_x,r_y)\) resets to the native band of the new point. On a shorter step reset to native after dropping by at least two bands or dropping across a segment. Otherwise retain the larger of the old and new native memories. A positive cross-segment increase selects the new native band. Tables need only the actual constant combinations at either endpoint.

Let the post-first-adjustment old obstacle on a selected body edge satisfy \(\mu_0\le\delta(w+r_x+r_y)\) when the roots agree. Here \(\delta\) includes the constant physical-to-clock conversion and the bounded movements in the first L/R adjustment. Pick absolute constants \(12\delta\le \epsilon_0\), \(4\epsilon_0<1/16\), and \(H_0\) sufficiently large, for example by first taking \(\epsilon_0\ll\alpha\) and then reducing \(\delta\). All permissible containers at an endpoint have units at most \(\epsilon_0m_j\le2\epsilon_0r\). In a fixed body/root virtual tree containing all its actual old role leaves and their adjacent LCAs, attach a passive ticket in the rear group of its highest affordable container and an active sentinel in the front group of its highest affordable container. Different memories and different directions may choose different containers. Put an actual terminal \(H\) in the last physical group of the highest compatible passive container of that old H base. Keep actual \(E\) fixed after its first regular L/R adjustment. Within the same body and passive container order tickets by increasing radius, with a strictly positive virtual unit less than the least positive input weight divided by 16. Virtual-only comparisons do not start actual clocks. All front groups at one old node share one real preorder traversal of its certificate tree. Likewise all last physical groups. This keeps their adjacent gaps within the old amortized budget.

For a non-long, non-reset passive edge the remembered bottom never decreases. If its old order is backwards its LCA unit is at most \(12\delta m_{\rm head}\), affordable for the head. If its two chosen containers differ, they are either disjoint in the old forward order or the tail is strictly inside the head. Thus rear-to-rear is forward. In the reversed active selection, the tail memory is at least the head memory. Distinct containers are disjoint forward or the tail contains the head, so \emph{any} actual first-group observer in the tail container precedes the destination first group, old fixed \(E\), or compatible real last \(H\). At \(H\) its actual final container need not equal its active proof container. Both contain its old H base. The claimed order persists whether its final group contains the source or remains on the target's side. A long or genuinely resetting step may be backwards. Its final obstacle is at most the maximum of the old obstacle and the endpoint container units, including the actual H container or the choice of a proxy in the source container. Different roots use their genuine forward order and require no comparison of scalar key values.

\subsection{Exact passive price and first-writer induction}

Use the budgets and envelopes from Section~\ref{sec:marks} and the band debt \(P_{x,j}\) defined above. A passive ticket has true adjusted price \(R_{x,j}=d_x-r_x+A_x/4-P_{x,j}\). Its candidate \(V_{x,j}\) uses the current physical offer \(z_x\) in place of \(d_x\). Omit the index for a fixed band.

For a tight passive step \(x\to y\), put \(s=w+r_x-r_y\ge2(r_x-r_y)_+\). Then \(s+(A_y-A_x)/4\ge7s/8\). In unchanged memory the debt loses at most \((r_x-r_y)_+/8\), while raising the memory resets the target debt to zero. Therefore the true adjusted key is nondecreasing, and if \(r_y\le r_x\) the gain is at least \(w/2\). At equal containers a rise in radius is forward, while a nonrise pays the virtual micro-unit. At a short downward reset, \(m=m_{j_x}\ge2r_y\) and \(5s/8+P_{x,j_x}\ge(m-r_y)/8\ge m/16\), enough for the old obstacle and both new movements. At a long reset \(s\ge3w/4\) and the original weight pays. Thus each same-root passive tight step has \(R_x+\mu(x,y)\le R_y\).

For a genuine external tight writer \(p\), the regular L/R row and paid tail movement give \(K_p+\mu(p,I_x)\le d_x-r_x+e_x\) with \(e_x=0\) or \(b_x/8\). The native passive head has \(R_x\ge d_x-r_x+b_x/4\), leaving \emph{strict} positive margin even in the budget-ascent case. Attaching that passive head at a rear group can only improve the incoming relation. The external writer transmits its physical price to the specific old \(I_x\) chosen for this row.

At each real observation retire the least physical price among the tickets admitted by the tagged cut of Section~\ref{sec:online}. Write \(K_c\) for the key at callback \(c\). The inequality \(R_i+\mu(i,c)\le K_c\) suffices to admit the true price of ticket \(i\). For an earlier ticket this implies \(R_i\le K_c\), which belongs to its upper cut. For a later ticket the condition puts \(R_i\) strictly below the nominal left boundary. The cut is downward closed, and Section~\ref{sec:online} proves that admission of a true successor entails admission of its live tight predecessor. An overestimate at a protected receipt cannot win the physical-minimum comparison while that predecessor remains. Thus its first retirement has the exact physical price, and a ticket satisfying its sufficient deadline has retired by the end of the closure. Process earlier virtual roots in their root order, taking increasing physical minima with the whole earlier root admitted. Its protected writers belong to completed physical roots. Interroot dependencies within a body go forward in root order.

\subsection{Active propagation and proxy reuse}

Define \(u_x=d_x+r_x-B_x\) and the proof bound \(\widehat u_{x,j}=u_x+P_{x,j}\) along the backwards memory choice. The active offer from the physical price \(z\) is \(z+r_x-B_x\). The additional band debt enters only the proof. For a tight step the basic gain \(u_y-u_x\) is at least \(w\) when the radius increases and is nonnegative when it decreases. With unchanged memory a rise gives \(\widehat u_y-\widehat u_x\ge7w/8\). On a decrease both base and debt are nondecreasing. When the backwards rule raises to native at \(x\), the source debt is zero. Thus nonreset steps have \(\widehat u_y\ge\widehat u_x\). A short backwards downward reset gives \(P_x=0\), \(m=m_{j_y}\ge2r_x\). For \(r_y\ge m\) the gain is at least \(m/2\). For \(r_x\le r_y<m\) it is at least \(r_y-r_x+(m-r_y)/8\ge m/16\). For \(r_y<r_x\) the target debt alone is at least \(m/16\). Here \(w+r_x+r_y\le12m\), and endpoint units are at most \(4\epsilon_0m\). A long edge has base gain at least \(3w/4\). These gains cover the physical obstacles whenever a backwards movement may arise.

Now follow a tight high suffix starting at a genuine first-site high sentinel or just after the last low site. Suppose the current actual first-group callback \(c\) serves a selected site \(x\) in the same active container, at \(K_c\le\widehat u_x\), with the preceding selected source price available. For a next high \(y\) in the same container, if its specific passive ticket is ready, its exact price can be used under that same callback to continue. If that ticket remains unretired after the body closes at \(c\), write \(y^-\) for its address and \(X\) for the active container shared by \(c\) and the selected \(J_y\). Their passive and active positions use the same old \(J_y\) base. Thus \[
 K_c+\nu_X
 <R_y+\mu(y^-,c)+\nu_X
 \le d_y-r_y+\beta_y/4+4\epsilon_0r_y
 <u_y .
\] The available preceding raw price gives a genuine offer \(u_y\) to its actual \(J_y\), whose deadline is therefore met. At that high site's own real observation, \(K_{J_y}\ge D_y-B_y>d_y+\alpha r_y-B_y\ge R_y+2\epsilon_0r_y\). Its precise passive ticket is ready there. If \(c\) happened to equal this very \(J_y\), the unretired branch would already be impossible. For a change of active container, the ordinary forward placement or the paid reset gives \(K_c+\mu(c,J_y)\le\widehat u_y\). Actual original edge transmission offers \(u_y\le\widehat u_y\). Different roots send only forwards.

The consecutive already-ready sites do not require repeated scans. On retirement register a distinct once-only item for each (body, passive old fiber and forward memory, active old fiber and backward memory, actual container). The first matching first-group callback at or after registration drains the item after its passive closure, including items registered in that closure. A forced callback also drains these items when its own direct bank is empty. Each item retains and sends from its retired raw price. Allocate sentinel copies before the proof's high classification is known.

If an earlier callback \(c_0\) drained the item, it sent the same feasible candidate to the same receiver \(y\). For a live same-root real receiver \(y\), clamp by \(F_y(c_0)\), the numerical endpoint of the cut \(A_y(c_0)\) defined by the current LCA slice. It is the right endpoint when the receiver child is earlier and the left endpoint otherwise. In the former case a closed terminal cut has already exhausted that child, so a still-live earlier receiver has an open right cut. By the calendar's LCA slice rule, \(F_y\) is nondecreasing in callback order and \(F_y(c)\le K_c+\mu(c,y)\). Therefore that earlier offer was no later than the ideal offer in the current proof.

Let \(U_y\) be the deadline for receiver \(y\) in the current induction step. The ideal send at \(c\) satisfies \(K_c+\mu(c,y)\le U_y\). If \(y\) has already fired by \(c\), its key is at most \(U_y\). A larger key would give \(K_c+\mu(c,y)<K_y\) and put \(c\) before \(y\). If \(y\) instead fires after \(c\), the earlier retained offer already bounds its key. For a cold later root, a genuine finite offer activates the root. Use the frontier bound only before the receiver fires.

The induction has two forms of progress. Either the current actual callback serves another already-ready site farther along the positive path, or a genuine timely callback is secured for the next site. A callback for a previously fired high site may occur earlier in actual event order than the current analytical step. The same-key frontier argument remains valid because the proof index is position on the finite physical path. Distinct actual terminal roles cannot be the same callback as a first-group sentinel.

At low \(x\) its true hard hook has barrier at most \(\epsilon\beta_x\), since the actual \(H_x\) only moves later after the regular adjustment. The actual reaching hard station sends \(D_x+16\beta_x\), giving \(K_H\le d_x+2\alpha r_x\). For its first edge to a high successor or terminal, \(w+r_y\ge\max(r_x,r_y)\). The new barrier is at most \(\max(\delta(w+r_x+r_y),2\epsilon_0r_x,2\epsilon_0r_y)\). Hence \(K_H+\mu\le d_x+w+r_y-B_y=u_y\) when \(2\alpha+2\epsilon_0+16/H_0<1\). The low gate's true raw data comes separately from its own terminal clone, which precedes it and satisfies \(R_x\le d_x-r_x+\beta_x/4\le D_x+16\beta_x\).

Any last high-terminal edge is transmitted directly from the preceding true physical price to the concrete \(E_y\) or \(H_y\). At native terminal memory \(P_y=0\), and \(u_y\le d_y+r_y-8\beta_y\) since \(B_y\ge8\beta_y\). The two scalar offers are \(d_y+r_y-8\beta_y\) and \(d_y+r_y+16\beta_y\), both at least their own physical lower bound. Frozen \(E_y\) can read its own terminal clone because its high lower bound \(D_y-16\beta_y>d_y+\alpha r_y-16\beta_y\) covers \(R_y+2\epsilon_0r_y\). The compatible \(H_y\) clone precedes its actual last slot. Thus the analytical terminal limit only upper-bounds the frontier, and the physical offer uses that terminal's actual phase.

For the external rows, high \(E\) stays in its first adjusted position. In a saturated positive edge \(w=r_x+r_y\), its \(8\beta_x\) margin can be arbitrarily small compared with \(r_x\), so moving it to a rear container is not justified. A low \(H_x\) sending on a positive or budget-down edge has an \(\Omega(r_x)\) margin and can pay its own \(O(\epsilon_0r_x)\) rear movement. A strong edge has \(\Omega(w)\) margin even for high H. On a budget-up external edge with tail radius \(r_x\) the receiving budget is at least \(64r_x\). The possible deficit \(2.1r_x\) and the tail movement fit the permitted \(e_y=b_y/8\). Direct zero-suffix high J or E heads have the large high lower bound to pay the prescribed front movement. A direct H head moves only later and retains its small incoming barrier. These are the four external sender cases for the next body.

Order the combined induction by the finite physical potential, without assuming every geometrically possible J copy ever fires on time. At a hard station or required E/H demand, the external writer of its chosen tree-body entry and the hard hook for a low demand are strictly earlier in that order, by strict increase of \(\Phi\) on every positive step. Knowing their guaranteed actual callbacks proves that any selected raw-prefix ticket is exact whenever it retires, even on an earlier unrelated callback. Apply the active suffix argument starting at the last already certified low H or the true external high entry. It delivers the required actual end gate. Intermediate high sites covered by an already-ready proxy need no assertion about their own actual clock keys. Body roots skipped without a genuine scalar cannot be ancestors of a required actual callback by this induction. Section~\ref{sec:output} uses the attained exterior entries to finish the computation.

Each original row has a constant number of role and memory copies. The number of actual callbacks, protected or otherwise, is \(O(n)\). Each positive ticket retires at most once. Section~\ref{sec:online} implements the chronological admission test on these rows and bounds the total cost by \(O(m+nL)\) even with repeated decreases at a high-indegree head.

\section{Chronological admission and execution}\label{sec:online}

Fix a soft body and an opened real execution root. Write \(b\) for its number of virtual tickets, \(Q\) for its number of real callback addresses, \(s=b+Q\), and \(I\) for the number of physical offers. A ticket \(i\) holds the best raw price \(z_i\) offered to its own address. Its admission value is \(V_i=z_i+\theta_i\), with fixed offset \(\theta_i\). For a passive ticket at site \(x\) in band \(j\), this offset is \(-r_x+A_x/4-P_{x,j}\). A finite raw price is the length of a source walk to the physical site. The inputs to the online algorithm include the addresses, their order in the native tree, and the current native stack. Future callback keys and unopened cell origins become available only as the calendar advances.

\begin{theorem}[Online propagation]\label{thm:online}
At each real callback the algorithm repeatedly retires a currently admitted ticket of least physical price. A retirement can make new offers at that callback, and the next extraction accounts for all of them. For the native hierarchy the total online work is $O(I+s\log(2+s))$. Every retired protected ticket has its true physical price. Every protected numerical deadline established by the physical-row proof is met.
\end{theorem}

An opened native root exhausts its real leaves. At a permanent cap visit the remaining children in their prescribed order, splitting an unopened range at its first remaining child. Each split registers one new child and each exhausted record is discarded once. These terminal callbacks can test receipts and perform the operations permitted by their own finite banks. A forced visit observes the state. A new walk requires a finite physical datum.

\subsection{The admission rule}

An open cut at \(u\) admits \(v<u\). A closed cut at \(u\) also admits \(v=u\). Order cuts by inclusion of the initial segments they define. For callback \(c\) and ticket \(i\), their lowest common ancestor \(X\) is serving an actual slice \(J_X(c)\) of a nominal cell \([a_X,a_X+\nu_X)\). This slice contains \(K_c\), intersects the ancestor slices, and can end at an inclusive permanent cap. If the ticket's child comes before the callback's child, use the right cut of this actual slice, including its upper endpoint exactly when the slice includes it. If the ticket's child comes later, use the open cut at the left endpoint. Write \(A_i(c)\) for the resulting initial segment.

\begin{lemma}[Order of cuts]\label{lem:online1}
For fixed $c$, moving $i$ left in leaf order enlarges its segment. For fixed $i$, moving to a later actual callback enlarges its segment.
\end{lemma}

For tickets before \(c\), moving left can expose a larger enclosing slice and hence a later right cut. For tickets after \(c\), moving left can expose a smaller nested slice and hence a later left cut. The cut for an earlier child contains \(K_c\), and the cut for a later child excludes it. For the time assertion compare the first different occurrences in the two nested traversals. In successive children of a common visit, a ticket in the earlier child changes from a nested cut to the enclosing right cut. A ticket in the later child changes from the enclosing left cut to a nested cut. A ticket in an intervening child changes from left to right. In distinct temporal visits the earlier right cut precedes or equals the later left cut. An ordinary shared boundary belongs to the later cell. An inclusive final cap ends that node's visits. These cases also cover intervening empty children.

Write \(\mu(u,v)\) for zero in forward leaf order and the LCA unit in backward order. Distinct roots use the global root order. A numerical deadline \(V_i+\mu(i,c)\le K_c\) implies tagged admission. For an earlier ticket this follows from \(V_i\le K_c\). For a later ticket it follows from \(V_i\le K_c-\nu_X<a_X\).

\begin{lemma}[Admission of writers and predecessors]\label{lem:online2}
A writer $p$ with $K_p+\mu(p,i)\le R_i$ has already run by any callback that admits the true adjusted price $R_i$. If $a+\mu(u,v)\le d$ and $d\in A_v(c)$, then $a\in A_u(c)$.
\end{lemma}

At the writer's own callback \(K_p+\mu(p,i)\) is outside \(A_i(p)\). For \(i\) in a later child, its open left cut excludes \(K_p\). For \(i\) in an earlier child, \(K_p+\nu_X\) reaches the nominal end, which lies outside its actual slice. Lemma~\ref{lem:online1} and downward closure now force a protected writer to precede the observing callback strictly. For the leg assertion a forward step follows from Lemma~\ref{lem:online1}. For a backward step put \(Y=\operatorname{LCA}(u,v)\). An outside observer gives both tickets the same cut. For an observer in \(Y\), every admitted value is below \(a_Y+\nu_Y\), and every value below \(a_Y\) is admitted for either ticket. Consequently \(a\le d-\nu_Y<a_Y\).

Suppose the first erroneous protected retirement at \(v\) offers \(z_v>d_v\). Downward closure admits its true adjusted price. Retrace its protected passive path using Lemma~\ref{lem:online2}. All predecessor true prices on this path are admitted at the current observation. Its exterior writer has already run. The first live ticket \(u\) on the forward path therefore has its exact raw price, written by the exterior writer or by the last correctly retired predecessor. It offers \(z_u=d_u\le d_v<z_v\). This contradicts the choice of a minimum physical price. The same argument forces a terminal's required tight path to retire before a closure with its numerical deadline can end. It applies to writes made during this very closure. When the path enters from an earlier root, drain that root in root order with its whole finite bank admitted. Its genuine writers have already had their real callbacks.

\subsection{Heap operations and static paths}

A Fibonacci heap with handles performs insertions and decreases in constant amortized time. On a heap of at most \(P\) items, deleting \(k>0\) specified handles costs \(O(F_P(k))\), where \(F_P(k)=k\log_2(1+P/k)\). The same bound reports and removes all entries below a given open or closed cut. An unsuccessful threshold query inspects its minimum once.

Let \(H_r\) be the number of nodes of degree at least \(r\). Number the surviving children of a node in linking order, starting at one. When its \(j\)th child was linked, its parent already had at least \(j-1\) children. The roots had equal degree at linking, and the child has lost at most one child since. Every node counted by \(H_{r+3}\) therefore has two distinct children counted by \(H_r\). Each child has one parent, so \(2H_{r+3}\le H_r\) and \(H_{3j}\le P/2^j\). For any \(k\) specified nodes their degree sum is at most \(\sum_{r\ge1}\min(k,H_r)\). Group the terms in threes and split at \(j=\lceil\log_2(P/k)\rceil\). The initial groups cost \(O(k(1+j))\) and the geometric tail costs \(O(k)\). Cut designated nodes to roots with ordinary loss and mark repair, promote the surviving children and consolidate once. The standard root and mark potentials and this degree sum pay for the batch. For a threshold query visit heap roots, prune failing subtrees and inspect the children of passing nodes. Consolidate the combined roots of the remaining forest once. The extra surviving degrees cost \(O(\log(2+P))\), absorbed by \(F_P(k)\).

Compress the static address tree with the LCAs of consecutive registered leaves in depth-first order. A branching node retains its native ID, child order and unit. Old real anchors supply physical frame locations. The shared native evaluator stores its current cell, actual endpoint cuts, first usable lower endpoint and inherited permanent cap at its indexed node, in constant work per already charged native event. All body data structures read this common record. Thus a live LCA's actual slice and a previously opened node's permanent cap are available in constant time.

\begin{lemma}[Placement of physical copies]\label{lem:online3}
Keep an inert old anchor at every relocated real leaf. A copy of the same host and vertical phase attaches to its own anchor by a zero-length certificate edge. Every old node $X$ still contains a connected certificate tree, since every copy in a new front or rear group at $X$ has its old anchor below $X$. Store each group as direct consecutive children in the preorder of that certificate tree. Visiting their anchors in this order costs at most twice the tree's length $S_X$. There are a fixed number of groups. Joining successive groups and their boundary representatives costs a further $O(S_X)$. The native normalization has $\sum_X S_X/\nu_X=O(N)$ on the global tree of $N$ addresses, which pays these new gaps once globally. A physical micro-node requires coincident phase-identical projections or an explicitly certified diameter at its own unit. Use integer order for virtual addresses.
\end{lemma}

Select a heavy child of greatest registered subtree size at every branching node. A ticket-to-root path crosses at most \(\log_2 s\) light edges. In one maximal heavy path, a hanging region is one particular light child. Number branching positions by depth \(t\), record unit \(\nu_t\), and note whether this child precedes the heavy continuation (left) or follows it (right). A real callback that follows the whole heavy path has a central position of depth \(+\infty\) for both running depth maxima. A singleton owner is handled directly. A terminal virtual leaf on that heavy path is a separate suffix region. Give this terminal leaf its own address.

Precompute the heavy-path visits of every real address. On one path let \(j\) be the current exit depth and let \(h\) be the lesser of the greatest past and greatest still-to-be-seen exit depths, counting the current address on both sides. A registered future address in this open root eventually fires. All regions of depth \(t>h\) lie farther along the heavy continuation than \(j\), and have one common admission cut \(D_c\). It is the open left cut if \(c\) exits left and the actual right cut if \(c\) exits right. Represent each such region in a suffix heap by its minimum \(V\). Call a depth \(t\le h\) warm. Past and future maxima move monotonically in opposite directions, so a depth enters and leaves the warm interval at most once each. Two cursors enumerate all crossed depths on the static path. The sum of all static path lengths is \(O(s)\). A depth has a linked list of its currently installed groups. A late insertion consults the current maxima immediately. This implements status changes on general word machines.

\subsection{Projection of a warm region}

A left exit at depth \(t\) projects to the open left cut of its current visit. A right exit projects to its actual right cut. At equal cuts put right exits first, in decreasing depth. Put left exits after them, in increasing depth. At equal side and depth use actual child rank. A central callback uses its key with an open central position after the ordinary open exits at that value and before a closed cut there.

\begin{lemma}[Alignment and order]\label{lem:online4}
Distinct hanging children project in their actual chronological order. If a shallower exit $c$ lies between two observations in a deeper heavy-path node $Y$, its endpoint $T$ is a nominal boundary of $Y$.
\end{lemma}

At the shallower node, successive visits use disjoint ordered slices. In one visit a left branch precedes everything nested in the heavy continuation and a right branch follows it. Equal left endpoints therefore order shallower first, and equal right endpoints order deeper first. A nested slice cannot end open at the enclosing lower endpoint. A nested singleton ending there has a closed right cut. Distinct children at one depth use their given ranks.

For alignment, a left exit bracketed by visits in \(Y\) must follow an earlier temporal visit to the shallower node. A bracketed right exit must precede a later visit. Its relevant endpoint \(T\) is consequently an ordinary boundary. If a child opens at \(z\) with local lifetime \(s_Y\), every parent boundary in \((z,z+s_Y]\) lies on its nominal grid. The opening rule anchors at the first such boundary. Subsequent boundaries remain aligned for integral width ratios. For an unaligned parent, \(2s_Y<\nu_{\rm parent}\), so no second subsequent parent boundary meets the child's lifetime. The earlier bracketing observation ensures all intervening nodes opened before \(T\), and the later observation ensures their lifetimes reach \(T\). Continue down the path.

Each warm hanging region maintains a heap of resident tickets ordered by \(V\). The warm master heap stores one handle per nonempty region. For minimum \(v\) use the tentative scalar \(v-\nu_t\) for a left group and \(v\) for a right group. A tentative scalar precedes all exact positions of equal numeric value. An eligible value or one in a shared parent cell and matching child cannot hide past the current projected position. For a shallow left group, a qualifying \(v\) is below the nominal right boundary, so \(v-\nu_t<a_t\). For a shallow right group and an observer outside its child, \(v\) must precede the actual left cut when that group follows the observer. Other shallow comparisons are bounded directly by the current projected right or left endpoint. A deeper qualifying group passes \(D_c\), and its tentative bound is at most \(v\).

For a promising group compute its actual dispatch cut. If its exit is deeper than \(j\), take \(D_c\). Otherwise read the true on-stack slice at its exit. Take its right cut when the group precedes or coincides with the observer child, and its open left cut when the group follows. Equality of children deliberately collects the whole current parent slice for possible descent. An item below its left cut is already admitted at the finer true LCA. For each fixed group these dispatch cuts are nondecreasing by the same ordered-occurrence proof as Lemma~\ref{lem:online1}.

When a tentative winner fails, replace its tentative key by an exact projected position. If \(v\) exceeds the permanent cutoff \(C\) of its exit node, give the group an infinite key while it stays warm. Cuts of deeper observations cannot exceed \(C\). A shallower observation is bracketed by a later visit with key at most \(C\). Reconsider on the first decrease to \(C\) or below, or upon transition to the suffix heap. For \(v\le C\) and an on-stack exit, start from its nominal left endpoint. Tentative success and actual failure put \(v\) in the current nominal cell or the next two. For an off-stack deeper exit start at the numeric endpoint \(T\) of \(D_c\). Lemma~\ref{lem:online4} puts \(T\) on the deeper grid. A left-group failure has \(T\le v\le T+\nu_t\) and a right-group failure has \(v=T\). At most two boundary comparisons find the start \(\ell\) of the nominal cell containing \(v\).

Let \(A\) be the inherited first usable lower endpoint. A left group takes the open left position at \(\max(\ell,A)\). A right group takes the earlier of the open cut at \(\ell+\nu_t\) and the closed cut at \(C\), with the same right-side depth and child ranks. These are the projections of that hanging child in the cell containing \(v\). Up to \(v\le C\) the intervening boundaries remain aligned by the opening rule, so Lemma~\ref{lem:online4} compares this possible occurrence correctly against later observers. Matching the same position in the same hanging child means that the parent slice is shared. Save the rejected dispatch cut and the nearby cell boundaries. A reduced minimum beyond that saved cut still lies in these known cells and needs only a constant-time classification and an ordinary heap decrease. A reduction that enters the saved cut qualifies at the next relevant hook by monotonicity. Changes in the identity of a group's minimum do not change its exit address.

\subsection{Ownership, live updates and accounting}

A ticket resides in one heavy-path owner, or in its body's global ready heap ordered by physical price. It starts at the root. At a callback traverse its heavy paths from the root. Drain the warm winners and the common-cut suffix winners. A qualifying ticket outside the observer's own hanging child becomes ready. In a matching child test the true LCA. Already admitted tickets become ready. The rest enter that child's owner for this particular parent-cell occurrence. A ticket can descend each static light edge only once.

The currently open matched occurrences form a stack. Before the next observation compare its stack with the old one, with \(O(\log(2+s))\) positions per stack. Residents whose matched occurrence has ended become ready. At the first different ancestor the new observer has passed that whole child in the same visit, or a new temporal visit begins after its old slice. Its new cut contains the ticket's entire old matched slice. A resident list enumerates exactly those tickets still owned there. Retire the minimum physical price from the ready heap. Raw writes made during this closure test the affected ticket directly at its true LCA, making a newly admitted value visible before the next extraction. Between observations keep one pending minimum per touched ticket and a list of distinct touched addresses. After ending obsolete occurrences, apply pending updates to their new owners.

There are two bulk operations for a particular matched child occurrence. Initialize it by sweeping the donor at its fixed right cut. Offers present at the first hook and arrivals from shallower owners before this sweep belong to that first batch. Remaining donor handles exceed the fixed cut. If a later decrease brings a member into the already active occurrence, transfer its new record immediately, retain its donor handle at the old value, and put that handle on the occurrence's cleanup list. After the first positive transfer, the donor's future minimum is irrelevant to every observer during the same parent-cell/child occurrence. Other donor entries may decrease normally. At expiry remove all specified stale handles as a single batch and regenerate the master proxy from the actual remaining minimum. Each actual registration carries one logical resident handle. A recycled donor record is inactive. Detach the donor proxy on the first positive transfer, so an empty visit costs constant work.

Let \(P\) be the number of distinct tickets that enter one owner occurrence. Its physical donor heaps have at most \(P\) handles even while old handles persist. A child occurrence with \(k\) transfers and \(r\) immediately ready entries uses two disjoint batches of total size at most \(k+r\). Concavity of \(F_P\) gives combined cost \(O(F_P(k+r)+k+r)\). Monotonicity of \(F_P(j)/j\) bounds this by \(O(F_P(k)+k+r\log(2+s))\). Charge the \(r\) entries to final readiness and the \(k\) transfers to the child cohort. The same charge pays detaching and restoring its proxy. A failed warm correction requires a group initialization or status change, a nonempty cohort, or an increase of the minimum following a final release. Between those events the saved cell range handles all decreases in constant amortized time. An actual group of \(g>0\) members can pay \(O(\log(2+P))\) from \(O(F_P(g))\). Subdivision among its disjoint temporal children and terminal members preserves this allowance by concavity.

In the tree of actual owner occurrences, the term \(k\log(P/k)\) telescopes on the successive population ratios for each ticket. Its sum is at most \(b\log(2+b)\). The remaining \(O(k)\) terms sum to \(O(b\log(2+s))\) because tickets cross only light edges. Ready-heap deletions cost \(O(b\log(2+s))\). Static path visits and comparison of occurrence stacks cost \(O(Q\log(2+s))\). Every raw offer pays constant work in addition to these charged transfers and retirements. This proves the stated bound.

\section{Output and running time}\label{sec:output}
The propagation pass computes the exact distances of the hard sites. In each soft body, run Dijkstra on the induced original edges with all attained exterior entries as seeds. On a fixed shortest path to a vertex of the body, take the last exterior entry. Section~\ref{sec:physical} supplies the exact distance at that entry. The remainder of the path stays in the body, so the local solve recovers the exact target distance. All other finite seeds are feasible upper bounds. A heap contains fewer than \(t\) sites and each site is extracted once. An incident edge causes at most one constant-amortized-time decrease per direction. These solves cost \(O(m+n\log(2+t))\).

Lift the quotient labels to all vertices in each zero-weight component. Search outward from \(s\) through incidences satisfying \(d(u)+w(uv)=d(v)\). Store the original edge ID at first discovery. Each finite-labeled vertex has a path consisting entirely of such incidences. Discovery ranks strictly decrease along parent pointers. This also handles zero-length cycles and parallel edges. Give every vertex outside the initial source component distance \(+\infty\).

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Use \(T=a_3\), \(L=a_4\) and \(k=t=2^L\) from Section~\ref{sec:primitives}. Sections~\ref{sec:marks} and~\ref{sec:quotient} bound the spanning tree, marking and nearest-mark passes. Proposition~\ref{prop:compile} constructs the ordered hierarchy in
\[
 O\!\left(m+n[L+\log(2+k+t)]+q[T+t+\log(2+k)]\right),
 \qquad q=O(1+n/k+n/t).
\]
As \(T<t\le 2T\), the final term is \(O(n+T)\) and \(\log(2+k+t)=O(L)\). During propagation, write \(I_j\) for the number of offers and \(s_j\) for the number of addresses in a body--root pair. The construction gives \(\sum_j I_j=O(m+n)\), \(\sum_j s_j=O(n)\), and \(s_j=O(t)\). Section~\ref{sec:online} therefore costs
\[
             O\!\left(\sum_j I_j+\sum_j s_j\log(2+s_j)\right)
                      =O(m+nL).
\]
The initial scans and final traversal are linear. The amortized bounds apply to each deterministic run, giving the claimed worst-case time.
\end{proof}

\section*{Acknowledgment}
The author used OpenAI's GPT-6.2 Astra to develop and review the proofs.

\end{document}